\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{graphicx,needspace}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[noadjust]{cite}
\usepackage{enumitem,aliascnt}
\usepackage[hidelinks]{hyperref}
\usepackage[figure]{hypcap}
\usepackage[nameinlink,noabbrev,capitalize]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}

\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Fp}{\overline{\mathbb F}_p}
\newcommand{\Qp}{\overline{\mathbb Q}_p}
\newcommand{\OO}{\mathcal O}
\newcommand{\GG}{\mathcal G}
\newcommand{\XX}{\mathcal X}
\newcommand{\mm}{\mathfrak m}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\st}{\mathrm{st}}
\newcommand{\crys}{\mathrm{cr}}
\newcommand{\ur}{\mathrm{ur}}
\newcommand{\art}{\mathrm{Art}}
\newcommand{\WD}{\mathrm{WD}}
\newcommand{\rec}{\mathrm{rec}}
\newcommand{\barR}{\overline R}
\newcommand{\barr}{\overline r}
\newcommand{\brho}{\overline\rho}
\newcommand{\wt}{\widetilde}
\newcommand{\sq}{\square}
\newcommand{\Frob}{\mathrm{Frob}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\CT}{\widehat{\bigotimes}}
\newcommand{\ct}{\widehat\otimes}
\newcommand{\red}{\mathrm{red}}
\newcommand{\bl}{\mathcal L}
\newcommand{\bP}{\mathcal P}
\newcommand{\bbT}{\mathbb T}
\newcommand{\cD}{\mathcal D}
\newcommand{\cA}{\mathcal A}
\newcommand{\mI}{\mathfrak a}
\newcommand{\Zcyc}{\mathcal Z}
\newcommand{\adop}{\operatorname{Ad}}
\DeclareMathOperator{\rk}{rank}
\newcommand{\univ}{\mathrm{univ}}
\newcommand{\bU}{\mathbf U}
\newcommand{\cH}{\mathcal H}
\newcommand{\cF}{\mathcal F}
\newcommand{\Fss}{\mathrm{F\text{-}ss}}
\title{The geometric Breuil--M\'ezard conjecture for\\potentially semistable $\GL_n$-valued lifts at all primes}
\hypersetup{pdfauthor={Qiyuan Gu},pdftitle={The geometric Breuil--M\'ezard conjecture for potentially semistable GL\unichar{8345}-valued lifts at all primes}}
\author{Qiyuan Gu\thanks{University of Chicago, Chicago, IL, USA. Email: \texttt{phoenix1203@uchicago.edu}.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove the geometric Breuil--M\'ezard conjecture for $\GL_n$ over every finite extension of $\Q_p$, in all ranks and at every prime. A single family of effective cycles gives both the potentially crystalline and the potentially semistable formulas. At a smooth point of each component of the Emerton--Gee stack we express a product of local multiplicities as a count of automorphic forms, up to a factor independent of the types. We compute this factor by intersecting global deformation conditions with the reduced component. Ordinary patching after base change proves finiteness of the intersection.
\end{abstract}

\section{Introduction}

When does a representation in characteristic $p$ admit a lift with prescribed Hodge--Tate weights and prescribed inertia on its Weil--Deligne representation? For two-dimensional representations of $G_{\Q_p}$, Breuil and M\'ezard~\cite[Conjecture 2.3.1.1]{BM} proposed to answer this question by computing the multiplicity of the special fibre of the lifting ring. The data specifying the lifts also determine a representation of $\GL_2(\Z_p)$. Their conjecture relates the multiplicity to the composition factors of its reduction modulo~$p$.

Let $F/\Q_p$ be finite with residue field $k_F$ and absolute Galois group $G_F$. Put $K_F=\GL_n(\OO_F)$ and $b=\binom n2$. A \emph{Serre weight} is an irreducible $\Fp$-representation of $\GL_n(k_F)$, inflated to $K_F$. For a continuous $\brho:G_F\to\GL_n(\Fp)$ we consider the framed lifting rings $R_{\brho}(P)$ with unrestricted determinant. The data $P=(\diamond,\lambda,\tau)$ specify potentially semistable $(\st)$ or potentially crystalline $(\crys)$ lifts, an integral dominant weight $\lambda_\kappa$ at each embedding $\kappa:F\hookrightarrow\Qp$, and an inertial type $\tau$. The labelled weights are $\lambda_{\kappa,i}+n-i$ for $1\le i\le n$, with the cyclotomic character of weight~$1$.

Working over a sufficiently large coefficient field with uniformizer $\varpi$, we put
\[
 V(P)=L_\lambda\otimes\sigma^\diamond(\tau),\qquad
 n_W(P)=[\overline{V(P)}:W],
\]
where $L_\lambda$ has highest weight $\lambda$ and $\sigma^\diamond(\tau)$ is any smooth type as in~\cite[Theorem 8.2.1]{EG}. We take Jordan--H\"older multiplicities after reducing any stable lattice. Denote by $Z(P)$ the fundamental cycle of the special fibre of the stack of lifts of type $P$, viewed on the reduced Emerton--Gee stack $\XX_{n,\red}$ for $F$ over $\Fp$.

\begin{theorem}\label{th:main}
For every prime $p$, every $n\ge1$ and every finite extension $F/\Q_p$, there is a unique family of effective integral cycles $\Zcyc_W$ of dimension $[F:\Q_p]b$ on $\XX_{n,\red}$, indexed by the Serre weights, such that for every $P$ and every $\brho$
\begin{equation}\label{eq:main}
 Z(P)=\sum_W n_W(P)\Zcyc_W,\qquad
 e\big(R_{\brho}(P)/\varpi\big)=\sum_W n_W(P)\,\mu_W(\brho).
\end{equation}
Here $e$ denotes Hilbert--Samuel multiplicity and $\mu_W(\brho)$ is the multiplicity of the framed pullback of $\Zcyc_W$ at $\brho$. The $\mu_W(\brho)$ are the unique nonnegative integers satisfying the second formula for both choices of $\diamond$ and all $\lambda,\tau$.
\end{theorem}

In the Breuil--M\'ezard formulation of the weight part of Serre's conjecture~\cite[\S3]{GHS}, effectivity gives a geometric description of the predicted weights~\cite[\S8.4]{EG},
\[
       W_{\rm BM}(\brho)=\{W:\mu_W(\brho)>0\}
                       =\{W:\brho\in\operatorname{Supp}\Zcyc_W\}.
\]
Since $R_{\brho}(P)$ is flat and its special fibre has positive multiplicity whenever it is nonzero, a lift of type $P$ exists if and only if $\overline{V(P)}$ has a constituent in $W_{\rm BM}(\brho)$. Here $e(0)=0$. The same set of weights tests existence with arbitrary monodromy and with monodromy zero.

Breuil and M\'ezard considered weights $(0,k-1)$ with $1<k<p$, a determinant condition and residual representations with scalar endomorphisms. Kisin's work on potentially semistable deformation rings and modularity lifting~\cite{Kis,KisICM} related their multiplicities to patched modules. Pa\v{s}k\=unas~\cite{Pas} gave a local proof over $\Q_p$ for $p\ge5$ and residual representations with scalar endomorphisms. Tung~\cite[Corollary 8.0.2]{Tung} treated $\GL_2(\Q_2)$, including extensions of a residual character by itself. Over arbitrary $F$, Gee and Kisin~\cite[Theorem~A]{GK} proved the potentially Barsotti--Tate formula for $n=2$ and $p>2$.

Emerton and Gee first formulated identities of cycles on framed deformation spaces~\cite{EG14}. Their moduli stack then made it possible to ask for a single identity before choosing $\brho$~\cite[Conjecture 8.2.2]{EG}. In higher rank, Feng and Le Hung~\cite[Theorem 1.3.1]{FLH} constructed cycles for a class of unramified reductive groups with a genericity condition on the tame type depending on the weight. Bartlett, Le Hung and Levin~\cite[Theorem 1.3]{BLL} proved the potentially crystalline formula in rank three at $p\ge5$ for every inertial type and labelled weights $(2,1,0)$.

A coefficient of $Z(P)$ can be read at a single smooth point $x$ of a component $C$, away from the other components~\cite[Remark 8.3.7]{EG}. If $\rho_x$ represents $x$, the nonzero special fibres $R_{\rho_x}(P)/\varpi$ all have the same underlying reduced scheme. The multiplicity
\[
                        m_x(P)=e(R_{\rho_x}(P)/\varpi)
\]
records the generic length along $C$. To compare these lengths we realize all of them by counting automorphic forms at a fixed level.

\begin{theorem}\label{th:count}
Suppose $n\ge2$. Each component of $\XX_{n,\red}$ has a dense open as in \cref{lem:points}. For each point $x$ of this open defined over a finite field there are a totally real field $K$ with $K_v\simeq F$ for all $v\mid p$, a definite unitary group over $K$ split at these places, a level $U$ hyperspecial above $p$, a residual Hecke eigensystem $\mm$ and a positive integer $c_x$ such that
\begin{equation}\label{eq:count}
 \dim_E\cA\left(U,\bigotimes_{v\mid p}
       \big(V(P_v)^\vee\otimes D_F\big)\right)_{\mm}
   = c_x\prod_{v\mid p}m_x(P_v),
 \qquad D_F=\prod_{\kappa:F\hookrightarrow\Qp}(\kappa\circ\det)^{1-n}.
\end{equation}
The $P_v$ vary independently. Here $E$ is any sufficiently large coefficient field and $\cA$ is the space of algebraic automorphic forms of \cref{def:forms}.
\end{theorem}

Fixing all but one $P_v$ so that the corresponding multiplicities are positive makes the right side of~\eqref{eq:count} a positive multiple of $m_x(P)$. On the left, reduction of a lattice and exactness in the coefficient make the dimension an additive function of the reduction class of $V(P)$. This gives \cref{th:main} in \cref{sec:cycles}.

The main issue in~\eqref{eq:count} is the independence of $c_x$ from the local types. We present a polarized global deformation ring over the unrestricted local rings and impose the same global equations on each product of local lifting rings. At $p=2$ a determinant relation is absorbed by the choice of characters at one auxiliary place, where exactly half the choices satisfy it. Once the intersection is finite, the remaining equations form a system of parameters on the common reduced special fibre. They define a finite map to a formal affine space. Its degree on the full special fibre is its degree on the reduced fibre times the product of the generic lengths. In characteristic zero, reciprocity~\cite{GLN} identifies the points over the origin with automorphic representations, and the adjoint Selmer theorem of A'Campo, Hevesi, Thorne and Whitmore~\cite{AHTW} makes each point contribute one.

The finiteness assertion concerns the reduced special fibre alone. On a dense open of $C$ there is a full flag whose graded characters are constant on inertia. After a finite extension they become unramified on the whole reduced formal neighbourhood of $x$. We can therefore prove finiteness for all $P_v$ at once by patching a single ordinary space over the larger field. This use of reduced supports is related to the comparison of deformation problems for $\GL_2$ in~\cite[\S4.2]{EGPZ}. We compute the intersection in \cref{sec:deform,sec:reciprocity,sec:intersection}. After constructing the ordinary lift in \cref{sec:family}, we compare the ordinary deformation rings of \cref{sec:local} with the spaces of forms in \cref{sec:forms} and prove finiteness in \cref{sec:patch}.

\section{Cycles and Serre weights}\label{sec:cycles}

Let $E/\Q_p$ be a finite extension over which the data under consideration are defined, with integers $\OO$, uniformizer $\varpi$ and residue field $k$. We enlarge $E$ when necessary. Local reciprocity $\art_F$ sends uniformizers to geometric Frobenius. We use the Hodge--Tate convention of~\cite[\S\S1.9, 3.2]{GHS} for $\lambda$ and write $h$ for a filtration jump, so the cyclotomic character $\epsilon$ has jump $-1$. In decreasing order the jumps of a lift of type $P$ are
\begin{equation}\label{eq:jumps}
             h_{\kappa,i}=-\lambda_{\kappa,n+1-i}-(i-1).
\end{equation}
An inertial type is an $n$-dimensional representation of $I_F$ with open kernel extending to the Weil group. The ring $R_{\brho}(P)$ is the reduced $\OO$-flat quotient of the framed ring $R^\sq_{\brho}$ with the prescribed characteristic-zero points~\cite{Kis}. It has relative dimension $n^2+[F:\Q_p]b$ when nonzero~\cite[Theorems 1.2.1--1.2.2]{KisICM}.

In $V(P)$ the tensor factors of $L_\lambda$ are evaluated via the respective $\kappa$. We use the local Langlands correspondence $\rec$ in the normalization of Harris and Taylor~\cite[Introduction, pp.~1--2]{HT}. For any irreducible smooth generic representation $\pi$ of $\GL_n(F)$, the multiplicity of $\sigma^\st(\tau)$ in $\pi$ is one if the Weil part of $\rec(\pi)$ restricts to $\tau$ and zero otherwise. For $\sigma^\crys(\tau)$ the monodromy operator $N$ must also vanish. We take $\sigma^\crys(1)=\mathbf1$. Every simple constituent of a reduction is a Serre weight since the first congruence subgroup of $K_F$ is pro-$p$.

\begin{lemma}\label{lem:points}
On each geometric irreducible component $C$ of $\XX_{n,\red}$ there is a dense open of smooth points lying on no other component with the following properties. For $x$ on this open over a finite field, let $A_x$ be the framed versal ring of $C$ at $x$, taking $k$ large enough to define $x$.
\begin{enumerate}
\item $A_x$ is a power series ring of dimension $n^2+[F:\Q_p]b$ over $k$. For every nonzero $R_{\rho_x}(P)$ we have $(R_{\rho_x}(P)/\varpi)_{\red}=A_x$ as quotients of $R^\sq_{\rho_x}$, and the coefficient of $C$ in $Z(P)$ is $m_x(P)$.
\item The representation over $A_x$ admits a full invariant flag by direct summands. Each graded character is constant on $I_F$.
\item For some $\lambda$, $m_x(\crys,\lambda,1)>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
By~\cite[Theorem 6.5.1 and Proposition 5.3.8]{EG}, with the corrections in~\cite[items (60), (73) and \S3]{EGerr}, the universal family on a dense open of $C$ has a filtration with quotients
\[
                   \bl_i\otimes\ur_{\alpha_i}\otimes\psi_i.
\]
Here $\bl_i$ is a line bundle, $\alpha_i$ is a unit parametrizing an unramified character and $\psi_i$ is fixed after shrinking the open. We intersect with the smooth locus off the other components. The line bundles trivialize on the framed formal neighbourhood. The equivalence with Galois representations on Artin quotients~\cite[\S\S3.6.1--3.6.4]{EG} respects these exact sequences and change of coefficients. Indeed, on the \'etale $(\varphi,G_F)$ side the sequences can be checked after faithfully flat extension to the Witt vector period ring. The inverse limit of the flags gives (ii).

The dimension and the occurrence of $C$ in a crystalline special fibre of trivial inertial type follow from~\cite[Lemma 8.1.3 and its proof]{EG}. By~\cite[\S8.1, (8.1.5)--(8.1.6)]{EG} the support of each type is a union of components and the cycle pulls back to the fundamental cycle on the framed ring. At $x$ only $C$ can occur. Since $A_x$ is regular, the generic length of the special fibre along $\Spec A_x$ equals its Hilbert--Samuel multiplicity at $x$.
\end{proof}

On the automorphic side, let $\bU$ be a definite unitary group over a totally real field $K$ and let $U\subset\bU(\A_K^\infty)$ be compact open. At one split place over an odd prime different from $p$ and unramified in $K$ we take first principal congruence level. The local logarithm shows that this subgroup is torsion free. The stabilizers on the double quotient are finite by definiteness and hence trivial.

\begin{definition}\label{def:forms}
For a finitely generated $\OO$-module $M$ with continuous $U$-action, the space of algebraic automorphic forms is
\[
 \cA(U,M)=\{f:\bU(K)\backslash\bU(\A_K^\infty)\longrightarrow M
       \text{ continuous} \mid f(gu)=u^{-1}f(g)\ \ (u\in U)\}.
\]
We use the same notation over $k$ and $E$. A subscript $\mm$ denotes localization at a residual system of eigenvalues of the spherical Hecke operators at split places outside a finite set containing the places above $p$ and those where $U$ is not hyperspecial or acts nontrivially on $M$.
\end{definition}

Evaluation on double coset representatives identifies $\cA(U,M)$ with a finite direct sum of copies of $M$. Localization is exact and commutes with reduction, since the finite Hecke algebra over $\OO$ splits into its local factors. More explicitly, for a fixed free coefficient lattice $M_0$ and a variable representation $M$ of a finite quotient $\Gamma$ of $U$, evaluation represents the functor $M\mapsto\cA(U,M_0\otimes M)$ by a finite free $\OO[\Gamma]$-module. The Hecke operators act naturally, so their localization idempotent cuts out a projective summand $P_{\mm}$ with
\[
 \cA(U,M_0\otimes M)_{\mm}
          \simeq\Hom_{\OO[\Gamma]}(P_{\mm},M).
\]
In particular the localized space is free over $\OO$ for free coefficients. Any finite set of reduced coefficient modules factors through a common finite quotient.

\begin{proof}[Proof of \cref{th:main} assuming \cref{th:count}]
In rank one, the restriction to units under reciprocity is
$u\mapsto\tau(\art_F(u))\prod_\kappa\kappa(u)^{\lambda_\kappa}$, the character $V(P)$. When its reduction agrees with $\brho$ on inertia the ring has one free unramified parameter. Otherwise it is zero. Each weight therefore gives the component specified by its character of inertia, with coefficient one.

For $n\ge2$ fix $x$ on $C$ as in \cref{lem:points} and one place $v_*\mid p$ in \cref{th:count}. At every other $v\mid p$ fix $P_v$ with $m_x(P_v)>0$. Write $h_W$ for the dimension over $\Fp$ of the localized space with coefficient $W^\vee\otimes\overline D_F$ at $v_*$ and the fixed reductions elsewhere. Exactness and~\eqref{eq:count} give, as $P=P_{v_*}$ varies,
\begin{equation}\label{eq:atx}
 m_x(P)=\sum_W n_W(P)u_{C,W},\qquad
 u_{C,W}=\frac{h_W}{c_x\prod_{v\mid p,\,v\ne v_*}m_x(P_v)}\in\Q_{\ge0}.
\end{equation}
Choose one lift $\lambda$ of each Serre weight in the sense of~\cite[Definition 3.3.2]{GHS}. The classes of these $\overline{L_\lambda}$ generate the integral Grothendieck group of $\GL_n(k_F)$ by~\cite[Example 3.3.3 and Lemma 3.3.5]{GHS}. Since $\sigma^\crys(1)=\mathbf1$, applying~\eqref{eq:atx} to $(\crys,\lambda,1)$ shows that each $u_{C,W}$ is an integer uniquely determined by the generic lengths along $C$.

It follows from \cref{lem:points} that $\Zcyc_W=\sum_C u_{C,W}[C]$ gives the first identity of~\eqref{eq:main}. The pullback formulas~\cite[(8.3.2)--(8.3.5)]{EG} give the second at every $\brho$, with $\mu_W(\brho)$ the multiplicity of the pulled-back cycle. The same integral generation proves uniqueness.
\end{proof}

\section{Polarized deformation rings}\label{sec:deform}

We now assume $n\ge2$. To obtain the finite map in the introduction, we need as many parameters as the dimension of the local special fibre with the presentation variables adjoined. The global relations and the equations removing the frames supply these parameters. At $p=2$ there is one extra relation, which we identify by evaluating the determinant at $-1$.

Let $L/K$ be a CM quadratic extension of a totally real field, unramified at all finite places, with $4\mid[K:\Q]$. Write $\delta$ for its quadratic character and put
\[
                \mu=\epsilon^{1-n}\delta^n,\qquad D=[K:\Q]b .
\]
Let $\Sigma$ be a finite set of split finite places of $K$ containing all $v\mid p$. We choose a place $\wt v$ of $L$ above each $v\in\Sigma$. In the notation $G_{K,\Sigma}$ we allow ramification at $\Sigma$ and infinity, and for $G_{L,\Sigma}$ at both places over each $v\in\Sigma$. We use
\[
 \GG_n=(\GL_n\times\mathbb G_m)\rtimes\langle j\rangle,\qquad
 j^2=1,\quad j(g,a)j=(ag^{-t},a),\quad \nu(g,a)=a,\quad \nu(j)=-1.
\]
Fix a subfield $k_1\subset k$ and a representation $\barr:G_{K,\Sigma}\to\GG_n(k_1)$ with multiplier $\bar\mu$ and inverse image of the identity component equal to $G_{L,\Sigma}$. Write $\barR$ for its matrix representation on this subgroup. We assume
\begin{equation}\label{eq:image}
              \barR(G_{L(\mu_{p^\infty})})\supset\SL_n(k_1)
\end{equation}
for $k_1$ sufficiently large. We keep $k_1$ fixed when enlarging the coefficient field $E$. At each real conjugation $c$ we have $\barr(c)=(C_c,1)j$ with $C_c$ symmetric, and at $p=2$ we require $C_c$ to be nonalternating.

We allow additional ramification at a finite set $Q$ of split places disjoint from $\Sigma$, again with a choice of $\wt v$. Write $G=G_{K,\Sigma\cup Q}$ and $H=G_{L,\Sigma\cup Q}$. The local framed lifting ring at $v$ is denoted $R_v^\sq$ and refers to the restriction of $\barR$ at $\wt v$. Set
\[
                R_{\rm loc}=\CT_{v\in\Sigma,\OO}R_v^\sq,\qquad
                t_\Sigma=|\Sigma|n^2 .
\]

\begin{definition}\label{def:polar}
For one fixed real conjugation $c$, let $B_Q$ represent strict equivalence classes of lifts $R$ of $\barR$ on $H$ for which some symmetric matrix $C$ lifting $C_c$ satisfies
\begin{equation}\label{eq:polar}
           R(chc)=\mu(h)C R(h)^{-t}C^{-1}\qquad(h\in H).
\end{equation}
The $\Sigma$-framed ring $B_Q^\Sigma$ parametrizes lifts of $\barr$ to $\GG_n$ with multiplier $\mu$ and frames lifting the residual bases at $\Sigma$, modulo simultaneous strict change of basis.
\end{definition}

By absolute irreducibility and Chenevier's theorem~\cite[Theorem 2.22(i), Example 3.4 and Remark 3.5]{Che}, the deformation of $\barR$ is determined by its characteristic polynomials, whose coefficients topologically generate its universal ring. Consequently the equalities of characteristic polynomials in~\eqref{eq:polar} cut out a closed quotient. The intertwiner is unique up to scalar. We can normalize it at a unit entry so as to lift $C_c$. Its transpose is a scalar multiple of itself, with scalar of square one reducing to $1$. This gives symmetry for odd $p$. At $p=2$ a unit diagonal entry gives the same conclusion.

Keeping track of the choice of $C$ gives
\begin{equation}\label{eq:frame}
                   B_Q^\Sigma\simeq B_Q[[f_1,\ldots,f_{t_\Sigma}]] .
\end{equation}
Indeed, after fixing the first frame we must choose a representative of the deformation on $H$ and a scalar for $C$. Absolute irreducibility makes these choices torsors under the formal completions of $\PGL_n$ and $\mathbb G_m$ at the identity, respectively. These data determine the lift on $G$ by $r(c)=(C,1)j$. The other frames contribute $(|\Sigma|-1)n^2$ parameters. Every local condition below is invariant under change of basis, so its ideal is extended from $B_Q$ under~\eqref{eq:frame}.

Write $q_v=\# k_v$ for the residue cardinality. A Taylor--Wiles place of level $a\ge1$ is a split place $v\nmid p$ where $\barR$ is unramified, $q_v\equiv1\bmod p^a$ and $\barR(\Frob_{\wt v})$ has $n$ distinct eigenvalues in $k$. Ordering them identifies
\begin{equation}\label{eq:twlocal}
 R_v^\sq\simeq\OO[\Delta_v][[y_1,\ldots,y_{n^2}]],\qquad
 \Delta_v=\big(k_v^\times(p)\big)^n,
\end{equation}
where $(p)$ denotes the maximal $p$-power quotient. The group algebra records the characters on units of the ordered lines via reciprocity~\cite[\S6.2.18, Lemma 6.2.19]{ACC}. The same description holds at $2$, since in an eigenbasis for arithmetic Frobenius $S$ the relation $STS^{-1}=T^{q_v}$ forces the off-diagonal entries of a pro-$2$ tame generator $T$ to vanish modulo successive powers of the maximal ideal. Indeed, no off-diagonal eigenvalue ratio reduces to $q_v$. The free parameters describe the eigenvalues and the ordered eigenlines.

Let $M=\mathfrak{gl}_n(k)$ with the adjoint action through $\barr$, so that $c$ acts by $X\mapsto-C_cX^tC_c^{-1}$. The trace pairing identifies $M^*=M^\vee(1)$ with $M(1)$. Write $h^i$ for cohomology dimensions and $\Sigma_\infty$ for the real places. We use the group
\[
 U_Q=\ker\left(H^1(G,M^*)\longrightarrow
             \bigoplus_{v\in Q\cup\Sigma_\infty}H^1(K_v,M^*)\right).
\]

\begin{proposition}\label{pr:presentation}
For a set $Q$ of Taylor--Wiles places the minimal number of generators of $B_Q^\Sigma$ over $R_{\rm loc}$ is
\begin{equation}\label{eq:g}
          g_Q=\dim U_Q-h^0(G,M^*)-D+n|Q|.
\end{equation}
For $Q=\varnothing$ the kernel $\mathfrak j$ of a minimal presentation
\[
          \bP=R_{\rm loc}[[z_1,\ldots,z_{g_\varnothing}]]
                                      \twoheadrightarrow B_\varnothing^\Sigma
\]
has at most $\dim U_\varnothing$ generators.
\end{proposition}

\begin{proof}
A relative tangent vector is a continuous cocycle with local trivializations, modulo a simultaneous change of basis. Thus the relative tangent space is $H^1(\mathcal C^\bullet)$ for
\[
 \mathcal C^\bullet=\operatorname{Cone}\left(C^\bullet(G,M)\longrightarrow
                    \bigoplus_{v\in\Sigma}C^\bullet(K_v,M)\right)[-1].
\]
Write $h_v^i=h^i(K_v,M)$ and let $s$ be the dimension of the kernel of localization of $H^1(G,M^*)$ at all places in $\Sigma\cup Q\cup\Sigma_\infty$. Poitou--Tate duality~\cite[I, Theorem 4.10]{Milne} gives
\begin{align*}
 \dim\coker\left(H^1(G,M)\to\bigoplus_{v\in\Sigma}H^1(K_v,M)\right)
      &=\dim U_Q-s,\\
 h^2(G,M)&=s+\sum_{v\in\Sigma\cup Q\cup\Sigma_\infty}h_v^2-h^0(G,M^*).
\end{align*}
For the first equality the annihilator is obtained by extending a functional on the local groups at $\Sigma$ by zero at $Q$ and infinity. Substitution in the cone sequence and the Euler characteristic formulas~\cite[I, Theorems 2.8 and 5.1]{Milne} give
\[
 \dim H^1(\mathcal C^\bullet)=
 \dim U_Q-h^0(G,M^*)+\sum_{v\in Q}h_v^2+
                          \sum_{v\in\Sigma_\infty}(h_v^2-h_v^0).
\]
At $Q$ local duality gives $h_v^2=n$. At real places $(h_v^0,h_v^2)=(b,0)$ for odd $p$. At $2$ the map $X\mapsto XC_c$ identifies the involution with transposition. The invariants are the symmetric matrices and the norm image consists of the alternating matrices. Thus $(h_v^0,h_v^2)=(n(n+1)/2,n)$, giving $h_v^2-h_v^0=-b$ in both cases.

For $Q=\varnothing$ the construction of~\cite[Lemma 2.2.11]{CHT} gives a relative obstruction space
\[
 \ker\left(H^2(\mathcal C^\bullet)\longrightarrow
                         \bigoplus_{v\in\Sigma_\infty} H^2(K_v,M)\right).
\]
For a small extension with kernel $I$, the multiplicative error of chosen global lifts and their local differences from the prescribed framed lifts give a class in $H^2(\mathcal C^\bullet)\otimes_k I$. Changing the lifts adds a coboundary, and a cochain trivializing the class corrects the lifts and the frames. This argument applies at $2$ as well. The obstruction restricts to zero at every real place because an invertible symmetric matrix lifts symmetrically. The displayed kernel has dimension $(\dim U_\varnothing-s)+s$ by the cone sequence and duality.

The relation bound now follows as in~\cite[Corollary 2.2.12]{CHT}. For $\bP/\mm_{\bP}\mathfrak j\to\bP/\mathfrak j$ a functional on $\mathfrak j/\mm_{\bP}\mathfrak j$ annihilating the obstruction gives a section over $R_{\rm loc}$ after pushout. Continuous lifts exist since the kernel is finite. By minimality $\mathfrak j\subset\mm_{R_{\rm loc}}\bP+(z_1,\ldots,z_{g_\varnothing})^2$, so changing lifts of the $z_i$ cannot change a relation in the pushout. The functional must therefore vanish.
\end{proof}

We now specialize to the fields used for the count. Put $p^*=p$ for odd $p$ and $p^*=4$ for $p=2$. We take $L$ linearly disjoint from $\Q(\mu_{p^*})$ over $\Q$ and $\Sigma=\Sigma_p\cup\{v_0\}$, where $\Sigma_p=\{v:v\mid p\}$. Here $v_0$ is a Taylor--Wiles place of level one over an unramified odd rational prime, with $q_{v_0}\equiv3\bmod 4$ if $p=2$. Write $g=g_\varnothing$. Over a splitting field a character $\omega$ of $\Delta_{v_0}$ gives a formally smooth quotient $R_{v_0,\omega}$ in~\eqref{eq:twlocal}.

\begin{lemma}\label{lem:sign}
The kernel $\mathfrak j$ of the presentation in \cref{pr:presentation} is generated by at most $g+D$ elements for odd $p$. For $p=2$ it is generated by at most $g+D$ elements together with the relation
\begin{equation}\label{eq:sign}
          \prod_{v\in\Sigma}
          (\det R_v^{\univ}\,\epsilon^b)(\art_{L_{\wt v}}(-1))=1 ,
\end{equation}
where $R_v^{\univ}$ is the universal local lift. For $p=2$ and any nonzero choices of type rings at $\Sigma_p$, exactly $|\Delta_{v_0}|/2$ characters $\omega$ make~\eqref{eq:sign} an identity on the product of the local rings.
\end{lemma}

\begin{proof}
The only possible invariants in $M^*$ are scalars by~\eqref{eq:image}, with character $\delta\bar\epsilon$. Thus $h^0(G,M^*)$ is zero for odd $p$ and one at $2$. By \cref{pr:presentation} it suffices at $2$ to show that~\eqref{eq:sign} gives a nonzero class in $\mathfrak j/\mm_\bP\mathfrak j$.

For a global lift put $\chi_R=\det R\,\epsilon^b$ on $H$. We have $\chi_R^c=\chi_R^{-1}$ and $\chi_R(s^2)=1$ for every $s\in G\setminus H$, since the square of $(A,a)j$ has matrix part $aAA^{-t}$ with $a=-\mu(s)$. The character is therefore trivial at inert places. For $u\in L^\times$ with $c(u)=-u$, the two factors over each split $v$ in the reciprocity law for $\chi_R(u)$ multiply to $\chi_{R,\wt v}(-1)$. This value is one outside $\Sigma$. We obtain~\eqref{eq:sign} over every Artin coefficient ring.

At $2$, $k_{v_0}^\times(2)$ has order two and is generated by $-1$. Sending this generator on a single line in~\eqref{eq:twlocal} to $1+\eta$ over $k[\eta]/(\eta^2)$ makes the linear term of the relation nonzero. It can therefore be included in a minimal set of generators. At $v\mid p$ the determinant on units is fixed by the labelled weights and $\det\tau_v$ by local class field theory, first on characteristic-zero points and then on the reduced flat ring. The signs on the $n$ lines at $v_0$ vary independently, proving the count.
\end{proof}

For $x$ as in \cref{lem:points}, suppose $L_{\wt v}=K_v\simeq F$ and $\barR|_{G_{L_{\wt v}}}\simeq\rho_x$ at every $v\mid p$. For $\mathbf P=(P_v)_{v\mid p}$ denote by $B(\mathbf P,\omega)$ the quotient of $B_\varnothing$ defined by $R_{\rho_x}(P_v)$ at $v\mid p$ and $R_{v_0,\omega}$ at $v_0$.

\begin{proposition}\label{pr:finite}
For every finite-field point $x$ of the open in \cref{lem:points} there exist $L/K$, $\barr$ and $v_0$ satisfying the preceding conditions, including~\eqref{eq:image} and the prescribed restrictions at $p$, for which $B(\mathbf P,\omega)$ is finite over $\OO$ for every $\mathbf P$ and every $\omega$.
\end{proposition}

The proof occupies \cref{sec:family,sec:local,sec:forms,sec:patch}. We first deduce \cref{th:count} from this proposition.

\section{Reciprocity and automorphic multiplicities}\label{sec:reciprocity}

To pass from the characteristic-zero points of $B(\mathbf P,\omega)$ to the dimension in~\eqref{eq:count}, we need both the monodromy operator at each place above $p$ and the multiplicity of a given base change on the definite unitary group.

Fix $\iota:\Qp\simeq\C$. A geometric representation is a continuous representation unramified outside finitely many places and de Rham at the places above the coefficient prime. We use the following form of reciprocity, also with other coefficient primes in \cref{sec:family}.

\begin{theorem}[Reciprocity~{\cite{GLN}}]\label{th:gln}
Let $L$ be a number field. There is a bijection between isomorphism classes of irreducible geometric representations $R:G_L\to\GL_n(\Qp)$ and $\mathrm{L}$-algebraic cuspidal representations $\pi$ of $\GL_n(\A_L)$. For every finite place $w$ of $L$,
\[
                  \iota\,\WD(R|_{G_{L_w}})^{\Fss}\simeq\rec(\pi_w).
\]
There is an integer $s$ for which $\pi|\det|^{s/2}$ is unitary and tempered. At a complex embedding the parameters of this twist are the characters $(z/|z|)^{s-2h}$ as $h$ runs over the corresponding filtration jumps of $R$.
\end{theorem}

In~\cite{GLN} the \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Fronts/TransfersAndConsequences.lean\#L10}{transfer theorem} and the \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/SecondPart.lean\#L12}{comparison of infinitesimal characters} supply the hypothesis of the \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Fronts/TransfersAndConsequences.lean\#L22-L23}{reciprocity theorem}. Its \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/AllWeights/GaloisRepresentations/AutomorphicToGalois/Statement.lean\#L22-L27}{matching condition} compares Satake roots with the eigenvalues of the inverse of arithmetic Frobenius. In the \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Functoriality/SmallRank/ClassFieldTheory/ArtinMap/Defs.lean\#L36-L43}{rank-one formula} the Weil group maps to the multiplicative group by the inverse of geometric reciprocity. The \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Functoriality/SmallRank/AutomorphicForms/Definitions/LocalLanglands.lean\#L15-L42}{local correspondence} has the normalization of~\cite[Theorem A]{HT} and extends from supercuspidals by segments and Langlands quotients. The \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Functoriality/SmallRank/GaloisRepresentations/WeilDeligne/Defs.lean\#L83-L88}{local parameter} records the character on $(\ker N\cap\operatorname{im}N^j)/(\ker N\cap\operatorname{im}N^{j+1})$ for each $j\ge0$, thus retaining the blocks of every length $j+1$.

At $w\mid p$ the \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Fronts/TransfersAndConsequences.lean\#L32}{period comparison} uses a matrix $Y$ whose columns form an invariant basis over a finite extension in $\Qp\otimes_{\Q_p}B_{\rm st}$. For a geometric Frobenius lift $g$ at a place of residue degree $f$ the \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Functoriality/SmallRank/PadicHodgeTheory/AdmissibleRepresentations/Defs.lean\#L62-L70}{defining identities} are
\[
                  \varphi^f(R(g)g(Y))=Yr(g),\qquad N_{\rm st}(Y)=YN .
\]
Together with the inertia action on the columns of $Y$, these give Fontaine's pair $(r,N)$. In the \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/AllWeights/PadicHodgeTheory/LocalGlobalCompatibility/Defs.lean\#L9-L13}{Hodge--Tate decomposition} a line of jump $h$ contributes $\epsilon^{-h}$, so the \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/AllWeights/PadicHodgeTheory/LocalGlobalCompatibility/Statement.lean\#L13-L22}{complex parameter} before the unitary twist has angular exponent $s-2h$ and absolute value exponent $-s/2$.

In cohomological normalization we write $\Pi^\natural=\Pi|\det|^{(1-n)/2}$ and denote by $R_\Pi$ the representation corresponding to $\Pi^\natural$. If $R$ is regular and satisfies~\eqref{eq:polar}, its correspondent $\pi$ satisfies $\pi^c\simeq\pi^\vee|\det|^{1-n}$ by strong multiplicity one. Comparing central absolute values gives $s=n-1$. Thus $\pi=\Pi^\natural$ with $\Pi$ conjugate self-dual and regular algebraic. The infinitesimal exponents $(n-1)/2-h_{\kappa,i}$ are those of the dual of the algebraic representation of highest weight $a_{\kappa,i}=h_{\kappa,i}-(n-i)$. In particular $a_{c\kappa}=-w_0a_\kappa$, where $w_0$ reverses the indices. At a chosen place of type $P$, \eqref{eq:jumps} gives
\begin{equation}\label{eq:dual}
       a_\kappa=-w_0\lambda_\kappa-(n-1)\mathbf1,\qquad
                      L_a\simeq L_\lambda^\vee\otimes D_F .
\end{equation}

Since $4\mid[K:\Q]$, there is a definite unitary group $\bU$ for $L/K$ quasi-split at every finite place~\cite[\S2.4]{Gue}. We take hyperspecial level at inert places and outside $\Sigma\cup Q$. At a split place $v$ a choice of $w\mid v$ identifies $\bU(K_v)$ with $\GL_n(L_w)$. For split $v\notin\Sigma\cup Q$, fix a uniformizer $\varpi_v$ and put
\begin{equation}\label{eq:satake}
       T_{w,i}=q_v^{i(i-1)/2}
       [U_v\diag(\varpi_v1_i,1_{n-i})U_v]\qquad (1\le i\le n).
\end{equation}
On $\Pi_w^{U_v}$ the eigenvalue is the $i$-th elementary symmetric function of the Satake roots of $\Pi_w^\natural$. We localize at the corresponding values for $\barR(\Frob_w)$ for both $w$ above $v$. The two identifications differ by inverse transpose up to conjugacy, so a root $\alpha$ at $w$ corresponds to $q_v^{n-1}/\alpha$ at $w^c$, in agreement with~\eqref{eq:polar}.

We take algebraic coefficient $L_a$ at the chosen places over $p$ and smooth factors $\sigma_v^\vee$ at split places. Via $\iota$ the function $g\mapsto L_a(g_\infty)^{-1}L_a(g_p)f(g_f)$ has algebraic action at infinity. Thus each contributing $\pi_{\bU}$ has infinity type $L_a^\vee$ and local multiplicity $\dim\Hom_{U_v}(\sigma_v,\pi_{\bU,v})$ at split finite places.

\begin{proposition}\label{pr:forms}
Over $\Qp$ the localized Hecke module decomposes according to conjugate self-dual cohomological cuspidal $\Pi$ on $\GL_n(\A_L)$ of the specified infinitesimal character, unramified at inert places and with residual representation $\barR$. The multiplicity of $\Pi$ is
\[
                      \prod_{v\ {\rm split}}\dim\Hom_{U_v}(\sigma_v,\Pi_w).
\]
Each $R_\Pi$ gives a unique deformation satisfying~\eqref{eq:polar}.
\end{proposition}

\begin{proof}
Labesse's theorem~\cite[Theorem 2.2]{Gue} transfers $\pi_{\bU}$ to an isobaric sum of conjugate self-dual discrete representations, matching split components, inert spherical parameters and infinitesimal character. The auxiliary odd prime of~\cite[\S2.3]{Gue} can be taken completely split in the normal closure of $L$, independently of $p$. By M\oe glin--Waldspurger~\cite[Th\'eor\`eme, p.~606]{MW} each summand has cuspidal support a sequence of consecutive twists. After twisting by $|\det|^{(1-n)/2}$ each term has integral exponents at infinity, hence is $\mathrm{L}$-algebraic and gives a Galois representation by \cref{th:gln}.

The places above split places have density one in $L$, since inert places have relative residue degree two. Thus the two sets of Hecke polynomials identify the residual semisimplification with $\barR$ by Chebotarev and Brauer--Nesbitt. Its absolute irreducibility forces a single cuspidal term.

Conversely, $\Pi$ descends to $\bU$ by~\cite[Theorem 2.2]{Gue}. By Chen and Zou~\cite[Theorem 2.1 and (2.4)]{CZ}, the near-equivalence class of the descent has an elliptic parameter in which a summand $\Pi_i\boxtimes S_{d_i}$ contributes the $d_i$ twists with exponents $(d_i-1)/2,\ldots,(1-d_i)/2$ to the transfer. Uniqueness of isobaric support forces the simple generic parameter $\Pi$. Its global component group is generated by the element mapping to the local central element. The character on this element is fixed by the inner form by the Kottwitz condition~\cite[\S2.2, following (2.5)]{CZ}.

At an inert place the inertia groups coincide, so trivial inertia and monodromy for $\Pi$ give an unramified unitary parameter. Its packet has a unique spherical member for the chosen hyperspecial subgroup, with a one-dimensional fixed space. Substituting these members at the finitely many nonspherical places preserves the multiplicity condition of~\cite[Theorem 2.6]{CZ}. The split and compact archimedean members are determined, giving one representation of multiplicity one.

By \cref{th:gln}, $R_\Pi^c\simeq R_\Pi^\vee\epsilon^{1-n}$. Since $\barR$ is absolutely irreducible, the lattice is unique up to homothety, and the intertwiner scaled to lift $C_c$ is symmetric by the argument after \cref{def:polar}.
\end{proof}

\begin{corollary}\label{cor:hecke}
The ring $B_Q$ acts through the spherical Hecke algebra on localized forms with free integral coefficients, also on summands cut out by commuting level operators. On each summand it acts through any conjugation-invariant local conditions satisfied by the characteristic-zero systems.
\end{corollary}

\begin{proof}
For a nonzero summand the spherical Hecke image $\bbT$ is a finite flat local $\OO$-algebra embedded in the product of the integer rings of the characteristic-zero systems. Each $R_\Pi$ factors through $H$ by the level condition and \cref{th:gln}. The characteristic polynomials of $(R_\Pi)_\Pi$ have coefficients in $\bbT$ by~\eqref{eq:satake}, Chebotarev and closedness. Chenevier's determinant over this product descends to $\bbT$ by~\cite[Corollary 1.14]{Che}. Since the residual representation is absolutely irreducible, it gives a lift over $\bbT$ by~\cite[Theorem 2.22(i) and Example 3.4]{Che}. The polarization equations of \cref{sec:deform} and the local conditions hold in each factor, hence in $\bbT$.
\end{proof}

\section{Intersection multiplicities}\label{sec:intersection}

We assume \cref{pr:finite} and compare two fibres of the finite map defined by the global equations. The generic point in characteristic $p$ gives the multiplicity of a product of cycles. The origin in characteristic zero gives a count of automorphic representations, provided that every point over it is simple.

\begin{lemma}\label{lem:transverse}
The algebra $B(\mathbf P,\omega)[1/p]$ is finite \'etale over $E$. At its points the rings $R_{\rho_x}(P_v)[1/p]$ for $v\mid p$ are formally smooth of dimension $n^2+[F:\Q_p]b$.
\end{lemma}

\begin{proof}
After extending coefficients, a point gives a representation $R$ of $G_L$, absolutely irreducible by~\eqref{eq:image}. The type conditions at the chosen places and~\eqref{eq:polar} at their conjugates make it regular de Rham. By \cref{th:gln} we have $R\simeq R_\Pi$ for a conjugate self-dual regular algebraic cuspidal $\Pi$. This is also the representation $r_{\Pi,\iota}$ of~\cite{AHTW} by the unramified polynomials and Chebotarev.

To verify the enormous image condition of~\cite[Definition 3.4]{AHTW}, take a diagonal element of $\SL_n(k_1)$ with distinct eigenvalues. The spectral projectors of its conjugates in $\SL_n(k_1)$ include every rank-one idempotent over $k_1$, since we may rescale one basis vector to adjust the determinant. These span the matrix algebra, as is seen from $E_{ii}$ and $E_{ii}+E_{ij}$ for $i\ne j$. By~\eqref{eq:image} we can lift the conjugates to the image of $G_{L(\mu_{p^\infty})}$. Hensel's lemma lifts the distinct eigenvalues, so the spectral projectors remain integral and span the matrix algebra in characteristic zero. Each simple submodule of $\ad R=\End(R)$ thus pairs nontrivially under the trace with a projector, hence with the algebra generated by the corresponding element. By~\cite[Corollary 5.3]{AHTW},
\begin{equation}\label{eq:selmer}
                         H^1_f(L,\ad R)=0 .
\end{equation}

Each $\Pi_w$ is generic. By~\cite[Lemma 1.1.3]{Allen} the Frobenius-semisimplified Weil--Deligne representation at $w\mid p$ admits no nonzero map to its twist by $1$. The same holds before Frobenius semisimplification, since an intertwiner respects the semisimple parts of Frobenius. By~\cite[Lemma 1.2.5, Theorem 1.2.7 and Remark 1.2.9]{Allen} the potentially semistable ring is smooth there and its tangent classes belong to $H^1_g=H^1_f$ for the local adjoint. The potentially crystalline quotient, when it contains the point, has the same dimension by~\cite[Theorems 1.2.1--1.2.2]{KisICM} and hence the same local ring.

A tangent vector to $B(\mathbf P,\omega)[1/p]$ now gives a class in $H^1_f(L,\ad R)$. At the conjugate places above $p$ this follows by duality, at both places over $v_0$ by the fixed inertial characters in~\eqref{eq:twlocal}, and elsewhere by unramifiedness. By~\eqref{eq:selmer} the deformation is trivial up to conjugacy, so the vector kills all characteristic polynomial coefficients. These generate the finite $\OO$-algebra $B(\mathbf P,\omega)$ since they generate it topologically and every $\OO$-submodule is closed. Thus the tangent space is zero, proving the assertion.
\end{proof}

Call $\omega$ compatible with $\mathbf P$ if $p$ is odd or if~\eqref{eq:sign} holds identically on the prescribed local rings. In $\bP$ take the $D+g$ relations of \cref{lem:sign} other than the sign relation, padding with zeros if necessary, and lifts of the $t_\Sigma$ frame variables in~\eqref{eq:frame}. Write $\Phi_1,\ldots,\Phi_d$ for these elements, where $d=t_\Sigma+D+g$. For compatible $\omega$ we have
\begin{align}
 A(\mathbf P,\omega)&=\left(
          \left(\CT_{v\mid p,\OO}R_{\rho_x}(P_v)\right)
                   \ct_\OO R_{v_0,\omega}\right)[[z_1,\ldots,z_g]],\nonumber\\
 B(\mathbf P,\omega)&=A(\mathbf P,\omega)/(\Phi_1,\ldots,\Phi_d).
 \label{eq:intersection}
\end{align}
The $\Phi_i$ are independent of the types because the local conditions descend under~\eqref{eq:frame}.

\begin{proposition}\label{pr:intersection}
There is a positive integer $e_x$, independent of $\mathbf P$ and of the compatible character $\omega$, such that
\begin{equation}\label{eq:degree}
          \dim_E B(\mathbf P,\omega)[1/p]=e_x\prod_{v\mid p}m_x(P_v).
\end{equation}
\end{proposition}

\begin{proof}
If a local ring vanishes both sides are zero. Otherwise $A=A(\mathbf P,\omega)$ is $\OO$-flat by~\cite[\href{https://arxiv.org/pdf/1310.0831v5\#page=82}{arXiv, p.~82}]{CEG}. By \cref{lem:points} and~\eqref{eq:twlocal} the reduction of its special fibre is the power series ring
\[
 C_x=\left(\CT_{v\mid p,k} A_x\right)
                     [[y_1,\ldots,y_{n^2},z_1,\ldots,z_g]]
\]
of dimension $d$. This is the same quotient of $\bP$ for all choices, since the characters of $\Delta_{v_0}$ all reduce to one. There is at least one nonzero choice with compatible $\omega$ by \cref{lem:points,lem:sign}.

Let $\Lambda=\OO[[T_1,\ldots,T_d]]$ and $\mathfrak t=(T_1,\ldots,T_d)$. The map $\Lambda\to A$ sending $T_i$ to $\Phi_i$ is finite by completeness, since $A/(\varpi,\mathfrak t)A=B(\mathbf P,\omega)/\varpi$ by~\eqref{eq:intersection} and this ring has finite length by \cref{pr:finite}. The induced map $\overline\Lambda=\Lambda/\varpi\to C_x$ is finite between regular local rings of the same dimension. By miracle flatness~\cite[Tag 00R4]{Stacks}, $C_x$ is free over $\overline\Lambda$ of rank
\[
                      e_x=\dim_k\big(C_x/(\overline\Phi_1,\ldots,\overline\Phi_d)\big).
\]
This positive integer is unchanged by extending the coefficient field.

The closed fibre thus determines the degree of $C_x$ over $\overline\Lambda$. To compare the fibres of $A$ at the incomparable primes $(\varpi)$ and $\mathfrak t$, it suffices to prove flatness at each of them. Both are specializations of $(0)$, as shown in \cref{fig:fibres}.

\begin{figure}[ht]
  \centering
  \includegraphics{figures/specializations.pdf}
  \caption{Specializations in $\Spec\Lambda$. The solid arrows preserve the fibre dimension of $A$. Along the dashed arrow the fibre dimension of $C_x$ is $e_x$.}
  \label{fig:fibres}
\end{figure}

The fundamental cycle of $A/\varpi$ is $(\prod_{v\mid p}m_x(P_v))[\Spec C_x]$ by the product formula~\cite[Lemma 2.2.14]{EG14}. Over $\operatorname{Frac}\overline\Lambda$ the only residue field is $\operatorname{Frac} C_x$, of degree $e_x$. Moreover $A\otimes_\Lambda\Lambda_{(\varpi)}$ is free over the discrete valuation ring $\Lambda_{(\varpi)}$ since $\varpi$ is a nonzerodivisor on $A$. Consequently
\[
              \rk_\Lambda A=\rk_{\overline\Lambda}(A/\varpi)=e_x\prod_{v\mid p}m_x(P_v).
\]

The local ring $\Lambda_{\mathfrak t}$ has residue field $E$ and dimension $d$. At each point above $\mathfrak t$ the local ring of $A$ is regular of dimension $d$ by \cref{lem:transverse} and~\eqref{eq:twlocal}. Indeed, after a finite coefficient extension making the point rational, completing there amounts to translating the variables of the local presentations to the point and taking their completed tensor product over $E$, with $g$ additional parameters. The dimensions add to $t_\Sigma+D+g$. Miracle flatness at these points now makes $A\otimes_\Lambda\Lambda_{\mathfrak t}$ finite free over $\Lambda_{\mathfrak t}$. Its fibre $B(\mathbf P,\omega)[1/p]$ therefore has dimension $\rk_\Lambda A$ over $E$.
\end{proof}

\begin{proof}[Proof of \cref{th:count} assuming \cref{pr:finite}]
Take level $K_F$ at each $v\mid p$, the first principal congruence subgroup at $v_0$ and hyperspecial level elsewhere, with the localization of \cref{sec:reciprocity}. By \cref{lem:transverse} the left side of~\eqref{eq:degree} counts geometric points. As $\omega$ varies over the compatible characters, these points correspond bijectively to the cuspidal base changes in \cref{pr:forms} with the coefficients of~\eqref{eq:count}. Indeed, \cref{th:gln} gives the correspondence, and~\eqref{eq:dual} gives the algebraic coefficient. The smooth type occurs once at each $v\mid p$ by~\cite[Theorem 8.2.1]{EG}. In the reverse direction the residual identification gives a unique deformation and the ordered residual eigenvalues at $v_0$ determine $\omega$. It is compatible by \cref{lem:sign}. In particular, if any local ring is zero the automorphic space is zero.

At $v_0$ the local representation is an irreducible principal series induced from characters trivial on principal units. Indeed~\eqref{eq:twlocal} gives a diagonal parameter, and the distinct residual eigenvalues and $q_{v_0}\equiv1\bmod p$ exclude ratios $|\cdot|^{\pm1}$~\cite[Theorem 4.2]{BZ}. By Iwasawa decomposition the fixed vectors form the representation induced from the corresponding Borel character over $k_{v_0}$. Its dimension is the number of complete flags in $k_{v_0}^n$. All remaining spherical multiplicities are one. Multiplying the degree of \cref{pr:intersection} by this flag count and the number of compatible characters in \cref{lem:sign} gives~\eqref{eq:count} with
\[
              c_x=e_x\,\#\operatorname{Flag}(k_{v_0}^n)
                        \begin{cases}
                          |\Delta_{v_0}|&p\ne2,\\
                          |\Delta_{v_0}|/2&p=2 .
                        \end{cases}
\]
\end{proof}

\section{An ordinary lift after base change}\label{sec:family}

For \cref{pr:finite} it suffices to control the reduced special fibre. The flag of \cref{lem:points} suggests imposing ordinary conditions after a finite extension. To start the patching argument we need one ordinary automorphic representation over that extension. We construct its Galois representation together with $\barr$, matching the polarizations at every real place.

\begin{proposition}\label{pr:lift}
Given a continuous $\rho_x:G_F\to\GL_n(k_0)$ with $k_0$ finite, there are data $L/K$, $\barr$, $v_0$ as in \cref{sec:deform} realizing $\rho_x$ at every chosen place above $p$. There is a totally real extension $K'/K$ with $L'=LK'=K'(\mu_{p^*})$ such that~\eqref{eq:image} holds over $L'$ and the following conditions hold.
\begin{enumerate}
\item Every $v\mid p$ in $K'$ splits in $L'$ and the local residual representation is trivial. The completions may be required to have arbitrarily large degree and to contain any prescribed $p$-power roots of unity.
\item $\barR|_{G_{L'}}$ has an irreducible geometric lift $R^0$ with $(R^0)^c\simeq(R^0)^\vee\epsilon^{1-n}$ and labelled filtration jumps $0,\ldots,n-1$. At $p$ it has trivial Weil--Deligne inertia and one monodromy block for $n\ge3$. For $n=2$ it is crystalline ordinary.
\item Away from $p$ the lift is unramified except at places over a finite set $\Sigma_b$ of split places of $K'$. There it has unipotent inertia, trivial residual representation and residue cardinality congruent to one modulo any prescribed power of $p$.
\end{enumerate}
\end{proposition}

The construction uses a family with a rational base point $o$. Its geometric monodromy will make the cover of determinant-preserving isomorphisms with a twist of $\barR$ geometrically connected. At $o$ we can calculate both the determinant and the real pairings. At the places over $p$ we will specialize near a point of maximal unipotent monodromy in rank at least three, and near an ordinary abelian variety in rank two.

\subsection{Families with special linear monodromy}

Let $V$ denote the rank $n$ summand of degree $d_0$ cohomology that we will specify for a smooth projective family over $Y_J$. Here $J$ is a cyclotomic field and $Y$ is smooth and geometrically connected over $\Q$ with $o\in Y(\Q)$. We write $\bar V$ for the reduction of the cohomology lattice at $p$. We choose the family and a coefficient field $k_1=\F_q\supset k_0$ so that
\begin{equation}\label{eq:fam}
 k_0^\times\subset(k_1^\times)^n,\qquad
 \bar V(\pi_1(Y_{\overline\Q}))=\SL_n(k_1),\qquad
                  \det\bar V_o(G_J)\subset(k_1^\times)^n .
\end{equation}
We can take $k_1$ arbitrarily large and containing $\mu_n(\Fp)$. Over a CM field containing $J$, the pairing of $V$ with its conjugate takes values in $\epsilon^{-d_0}$. At $o$ the forms $P_c(x,y)=\langle x,cy\rangle$ for real conjugations $c$ are symmetric and perfect, with nonalternating reduction at $2$. The labelled jumps are consecutive, starting at $M_\kappa$ with
\begin{equation}\label{eq:weights}
                     M_\kappa+M_{c\kappa}=d_0-(n-1).
\end{equation}

For $n=2$ take $J=\Q$, $d_0=1$ and a totally real field $M_0$ of degree $a$ in which $p$ is inert. We can prescribe $a$ by approximating a monic polynomial with distinct real roots at infinity and an irreducible polynomial modulo $p$. Taking $a$ divisible by $2[k_0:\F_p]$ ensures the first inclusion in~\eqref{eq:fam} for $k_1=\F_{p^a}$. Let $E_0/\Q$ be an elliptic curve with good ordinary reduction at $p$ and negative discriminant, obtained by weak approximation on Weierstrass coefficients. At $2$ one can take $y^2+xy=x^3+1$, of discriminant $-433$ and with four points modulo $2$.

We use the Hilbert--Blumenthal moduli space with polarization module the inverse different of $M_0$ and twisted full level as in~\cite[pp.~735--736, 759--760]{Taylor}. The base point is $A_0=E_0\otimes_\Z\OO_{M_0}$ with its trace polarizations. At two distinct odd primes away from $p$ and the discriminant of $M_0$, the level structure identifies the torsion with that of $A_0$ by $\OO_{M_0}$-linear isometries. The resulting fine moduli space is smooth and geometrically connected. In its complex uniformization the principal congruence subgroup of $\SL_2(\OO_{M_0})$ acts on the lattice $\OO_{M_0}^2$. The elementary unipotents in the level subgroup reduce onto both root groups at $p$. Thus the rank-two realization of $H^1$ over $M_0\otimes\Q_p$ has geometric image $\SL_2(k_1)$ after reduction. It has jumps $0,1$ and determinant $\epsilon^{-1}$, which reduces into $\F_p^\times\subset(k_1^\times)^2$. The alternating pairing composed with conjugation gives a symmetric form. At $2$ conjugation acts nontrivially on $E_0[2]$ by the sign of the discriminant, so the form on this plane is nonalternating. In a $p$-adic neighbourhood of $o$ the fibres have good ordinary reduction. After a finite local extension the frame cover of $\bar V$ splits in a smaller neighbourhood of $o$.

Suppose now that $n\ge3$. We choose the exponents in a Dwork family so that the weights of a diagonal torus on the off-diagonal matrix entries are all distinct. Take $a_0$ with $p^{a_0}-1$ divisible by $(|k_0|-1)$ times the prime-to-$p$ part of $n$. This ensures both $k_0^\times\subset(\F_{p^{a_0}}^\times)^n$ and $\mu_n(\Fp)\subset\F_{p^{a_0}}$. For $q=p^a$ let $a/a_0$ grow through integers prime to $2n$, and let $m$ be the largest divisor of $q-1$ prime to $2n$. The valuations of $q-1$ at the primes dividing $2n$ stay fixed. Thus $m\gg q$ and, for $q$ large, $\operatorname{ord}_m(p)=a$, since a proper subfield has cardinality at most $p^{a/2}$.

For a fixed multiple $B_0\ge5$ of $p$, put
\[
      (\beta_1,\ldots,\beta_n)=(1,B_0,\ldots,B_0^{n-2},-s_0),\qquad
                            s_0=1+B_0+\cdots+B_0^{n-2}.
\]
For a positive difference $B_0^r-B_0^s$, divisibility by powers of $B_0$ determines $s$ and hence $r$. The differences involving $-s_0$ are larger in absolute value. Thus the ordered differences $\beta_i-\beta_j$ for $i\ne j$ are distinct, also modulo $m$ for $m$ large. From the list of all residues modulo $m$ delete the $-\beta_i$ and add $n$ zeros, obtaining $(a_1,\ldots,a_m)$ of sum zero modulo $m$. Over $J=\Q(\mu_m)$, on $Y=\A^1\setminus\mu_m$ with $o=0$, take the family
\[
                        X_1^m+\cdots+X_m^m=mtX_1\cdots X_m\qquad\text{in }\mathbb P^{m-1}.
\]
In degree $d_0=m-2$ we use the eigenspace for $\prod_j\xi_j^{a_j}$ of
$\{(\xi_j)\in\mu_m^m:\prod_j\xi_j=1\}/\mu_m$. The projector is integral at $p$. By weak Lefschetz and Poincar\'e duality middle cohomology is torsion free and the pairing of opposite characters is perfect.

At $o$ the full diagonal group splits $V_o$ into the $n$ lines indexed by the translates $(a_j+\beta_i)_j$ with no zero entries. Each nonzero residue in the tuple occurs once. Thus the Fermat calculation in~\cite[proofs of Lemmas 3.8--3.9]{Qian} applies with missing residues $-\beta_i$. For an embedding $\kappa$ whose inverse acts on $\mu_m$ by $u\in(\Z/m)^\times$, the jump on the $i$-th line is
\[
                 M_\kappa+\#\{j:\langle u\beta_j\rangle<
                                                \langle u\beta_i\rangle\},
\]
where the brackets denote least positive representatives. These jumps are consecutive throughout the family and conjugate embeddings give complementary jumps in degree $m-2$, proving~\eqref{eq:weights}. Conjugation inverts the diagonal characters. The form $P_c$ is symmetric since $d_0$ is odd and $c$ acts by $-1$ on the target of cup product. The lines are mutually orthogonal with perfect restrictions, which gives nonalternation at $2$.

For a prime of $J$ of norm $Q_0$ away from $2mp$, let $G(r)$ be the Gauss sums of~\cite[\href{https://arxiv.org/pdf/2104.09761v1\#page=17}{arXiv, p.~17}]{Qian}. The determinant calculation~\cite[(3.1)--(3.2)]{Qian} uses only the missing residues, their distinctness and their sum zero for a tuple of this form. It gives
\[
             \det V_o(\Frob)=Q_0^{-b}
                      \left(Q_0^{(m-3)/2}\prod_i G(\beta_i)\right)^n .
\]
The factor in parentheses is a unit in $\Q_p(\mu_m)$ by the same calculation. Its residue belongs to $k_1$, and $Q_0$ reduces into $k_0^\times\subset(k_1^\times)^n$. This proves the determinant assertion of~\eqref{eq:fam} by Chebotarev.

\begin{lemma}\label{lem:monodromy}
For the Dwork eigenspace just constructed the geometric image of $\bar V$ is $\SL_n(k_1)$ for $q$ sufficiently large.
\end{lemma}

\begin{proof}
By~\cite[\S4, Theorem 5.3 and Lemma 10.1]{Katz}, over $Y\setminus\{0\}$ the geometric local system is the pullback by $t\mapsto t^m$ of a hypergeometric system with lists $\{\beta_i\}$ and $n$ zeros after cancellation. The local monodromy description holds in characteristic zero by tame specialization as in~\cite[proof of Lemma 10.2]{Katz}. For loops around $0,1,\infty$ of product one, the first two monodromies downstairs have matrices
\[
             A=\diag(\alpha_i),\quad \alpha_i=\zeta_m^{\beta_i},
             \qquad T=1+uv,\quad vu=0,
\]
where $u$ is a column, $v$ a row and $AT$ is unipotent. Indeed $T$ is a pseudoreflection of determinant one. We allow inversion of the primitive root $\zeta_m$. Evaluation of $\det(X-AT)=(X-1)^n$ at $\alpha_i$ yields
\begin{equation}\label{eq:di}
              d_i=u_iv_i=-\frac{(\alpha_i-1)^n}
                        {\alpha_i\prod_{j\ne i}(\alpha_i-\alpha_j)} .
\end{equation}
These are units at every prime away from $m$. Rescaling the eigenbasis to have $u_i=1$ gives an integral model there.

We first compute the image of this model modulo $p$. With $z_0$ the reduction of $\zeta_m$, put $A(z)=\diag(z^{\beta_i})$ and $D_0=\diag(\beta_i)$. Since $p\mid B_0$, we have $vD_0u=d_1-d_n$ in $k_1$. This scalar avoids all the values $\beta_j-\beta_i$ for $i\ne j$ once $m$ is large. Indeed~\eqref{eq:di} expresses it as a rational function of $z_0$ independent of $m$. At infinity $d_n=1+O(z_0^{-s_0})$ and $d_1$ has nonzero leading term of degree $n-1-s_0$, so the function is nonconstant. The orders of the $z_0$ tend to infinity.

Write $\Gamma=\langle A(z_0),T\rangle$ and $\mathfrak l=\operatorname{span}_{k_1}\{\adop(g)D_0:g\in\Gamma\}$. The off-diagonal entries of $TD_0T^{-1}$ are
$(\beta_j-\beta_i-vD_0u)u_i v_j$, all nonzero. Conjugation by $A(\mu_m)$ separates their distinct nonzero weights, giving $E_{ij}\in\mathfrak l$ for all $i\ne j$. For $X\in\mathfrak l$, the image of $A(z)XA(z)^{-1}$ modulo $\mathfrak l$ is a Laurent polynomial vanishing on $\mu_m$. Its exponent range is shorter than $m$, so its derivative at one vanishes too. Hence $[D_0,\mathfrak l]\subset\mathfrak l$, and conjugation gives the same inclusion for every spanning element. The brackets $[E_{ij},E_{ji}]$ now show that $\mathfrak l=\mathfrak{sl}_n(k_1)$, including when $p\mid n$.

To pass to the finite group, choose $g_1,\ldots,g_{n^2-1}$ giving a basis of this span. The map
\[
           (z_1,\ldots,z_{n^2-1})\longmapsto\prod_{i=1}^{n^2-1}
                                         g_i A(z_i)g_i^{-1}
\]
has a coordinate projection with invertible Jacobian at $(1,\ldots,1)$. After clearing monomials, the degrees of the coordinates and Jacobian numerator are bounded in terms of the fixed $\beta_i$ and $n$. The numerator vanishes at $O(m^{n^2-2})$ points of $\mu_m^{n^2-1}$ by the polynomial root bound. The other points are isolated and simple in their projected fibres, so B\'ezout bounds their number in any one fibre independently of $m$. The image on this set lies in $\Gamma$, so $|\Gamma|\gg m^{n^2-1}\gg q^{n^2-1}$. Its index in $\SL_n(k_1)$ is bounded. If the coset action were nontrivial its kernel would be central by perfectness and simplicity of $\mathrm{PSL}_n(k_1)$, impossible for large $q$. Thus $\Gamma=\SL_n(k_1)$. The image on the pullback has cyclic quotient in $\Gamma$, so perfectness gives the same image upstairs.

The reduction on the pullback is absolutely irreducible. Two stable lattices are then homothetic after extending scalars, by scaling one into the other with nonzero reduction. Betti--\'etale comparison therefore identifies the residual image on the cohomology lattice up to conjugacy. It lies in $\SL_n(k_1)$ and has its order.
\end{proof}

The next step uses a second coefficient prime. At a place above $p$ we want the residual $p$-adic representation to be trivial while the characteristic-zero monodromy has a single block.

\begin{lemma}\label{lem:near}
For $n\ge3$, after a finite extension of a completion of $J$ at $p$, there is a nonempty open set of local points with $\bar V$ trivial. For a global specialization over a CM field satisfying this local condition and with irreducible $V_p$, the Weil--Deligne parameter of $V_p$ there has trivial inertia and a single monodromy block.
\end{lemma}

\begin{proof}
Choose $\ell>n+1$ prime to $mp$. The integral model in \cref{lem:monodromy} is absolutely irreducible modulo $\ell$ downstairs, since the eigenvalues of $A$ are distinct and every off-diagonal entry of $T$ is nonzero. The $m$-th power map corresponds to a normal subgroup of the fundamental group. By Clifford's theorem the restriction to this subgroup is semisimple.

At infinity $AT$ is regular unipotent modulo either prime. Since $A-1$ is invertible and $AT-A$ has rank one, the $1$-eigenspace has dimension one. Taking the $m$-th power and inverting preserve the block size. The pullback therefore contains a single unipotent block, ruling out a nontrivial direct sum. This proves absolute irreducibility on the pullback at $\ell$ and identifies the cohomology lattice as in \cref{lem:monodromy}. In the coordinate $s=1/t$, geometric inertia at $s=0$ therefore acts on the two residual frame covers with orders $e_p$ and $e_\ell$, where $e_p$ is a power of $p$ and $e_\ell=\ell$.

For either order $e$, the cover pulled back by $s=u^e$ extends \'etale over $u=0$ in characteristic zero. A finite extension of the local field splits both fibres there and supplies the roots of unity. The implicit function theorem then trivializes the covers on sufficiently small disks. Each sheet is uniquely determined by its value at zero, so the deck action is the inertia permutation of the fibre at zero. The action on a nearby fibre is consequently given by the Kummer character of $s$. We may take $s$ arbitrarily small, an $e_p$-th power with valuation prime to $\ell$. This gives an open set with $\bar V$ trivial and with a regular unipotent element in the residual $\ell$-adic inertia image.

The $\ell$-adic coefficient field is unramified since $\ell\nmid m$. By quasi-unipotence and the description of the residual inertia action, every inertia eigenvalue is a root of unity reducing to one. A nontrivial such root has degree at least $\ell-1>n$, so inertia acts unipotently and reduction forces one block in characteristic zero. For an irreducible specialization $V_p$, \cref{th:gln} supplies a cuspidal representation. The Lefschetz trace formula with the character projector gives equality of the good Frobenius traces at $p$ and $\ell$ under embeddings agreeing on $\Q(\mu_m)$, since the other cohomological degrees have zero projection. By reciprocity in the other direction and Chebotarev, $V_\ell^{\rm ss}$ is the irreducible realization of the same cusp form. Hence $V_\ell$ is itself that realization. Compatibility at the places over $p$ transfers the assertion to $V_p$.
\end{proof}

\subsection{Polarized specializations}

We use~\cite[Lemma 4.1.2]{CHT} to prescribe Galois completions of totally real extensions while retaining linear disjointness from a given finite extension. We can also prescribe a possibly non-Galois completion $F$ at every place above $p$. In a degree divisible by $[F:\Q_p]$ we approximate a product of distinct defining polynomials of $F$ at $p$ and a polynomial with only real roots at infinity. Krasner's lemma gives the completions and an Eisenstein condition at a prime unramified in the given normal closure gives disjointness.

\begin{lemma}\label{lem:globalize}
The data $L/K$, $\barr$, $v_0$ in \cref{pr:lift} can be chosen with $\det\barR(G_L)\subset k_0^\times$ and with $C_{c_0}=P_{c_0}^{-1}$ in the chosen basis at $o$, for a fixed complex conjugation $c_0$ of $\overline\Q$.
\end{lemma}

\begin{proof}
Write $C_0=P_{c_0}^{-1}$, using the reduction of the pairing. Let $L_0$ be an imaginary quadratic field split at $p$ and take $K_0$ totally real of degree divisible by four, disjoint from $L_0(\mu_{p^*})$, with all completions at $p$ isomorphic to $F$. The group
\[
             \mathcal B=\Gal(K_0 L_0(\mu_{p^*})/K_0)
\]
is the product of the quadratic and cyclotomic groups. For $\gamma\in\mathcal B$ write $e(\gamma)\in\{0,1\}$ for its action on $L_0$ and $\bar\mu(\gamma)$ for the prescribed multiplier. Consider the subgroup of $\GG_n(k_1)\times\mathcal B$ given by
\[
 \cH=\left\{\big((A,a)j^{e(\gamma)},\gamma\big):
     (-1)^{e(\gamma)}a=\bar\mu(\gamma),\
                    \det A\in(\det C_0)^{e(\gamma)} k_0^\times\right\}.
\]
The inverse-transpose rule gives closure under multiplication. The projection $\cH\to\mathcal B$ is onto with kernel containing $\SL_n(k_1)$.

We use Calegari's potential inverse Galois theorem~\cite[Proposition 3.2]{Cal} with group $\cH$ and field to be avoided $K_0 L_0(\mu_{p^*})$. At $p$ the prescribed local homomorphisms have matrix coordinate $\rho_x$ and the natural projection to $\mathcal B$. At real places the matrix and multiplier coordinates are $(C_0,1)j$. This gives a Galois extension $M_1/K_*$ with group $\cH$, with $K_*/K_0$ totally real and split at $p$, and $M_1$ disjoint from $K_0 L_0(\mu_{p^*})$ over $K_0$.

To identify the quotient with the given cyclotomic and quadratic characters, we pass to the fixed field of the graph of $\cH\to\mathcal B$ in
\[
            \Gal(M_1 L_0(\mu_{p^*})/K_*)=\cH\times\mathcal B .
\]
The graph projects isomorphically to $\cH$. It contains the decomposition groups at real places and at places over $p$, since the two projections to the abelian group $\mathcal B$ agree there by the local prescriptions. Thus these places split in the change of base. At $p$ a conjugation by the other component of $\GG_n$ interchanges the two places over $v$, so we may choose $\wt v$ with the prescribed matrix representation. A global conjugation gives $C_{c_0}=C_0$. At $2$ all real matrices are nonalternating.

Finally a disjoint totally real extension split at $p$ absorbs the ramification away from $p$ by including the local splitting fields in its completions. Denote the resulting field by $K$ and put $L=KL_0$. The extension $L/K$ is unramified at finite places. The full quotient $\mathcal B$ is retained, giving disjointness of $L$ from $\Q(\mu_{p^*})$. Perfectness of $\SL_n(k_1)$ gives~\eqref{eq:image}. Over the identity on $L_0$ and, on the cyclotomic factor, the identity for odd $p$ or complex conjugation at $2$, the group $\cH$ allows every determinant-one matrix. Chebotarev applied to a split regular such matrix gives $v_0$.
\end{proof}

\begin{proof}[Proof of \cref{pr:lift}]
We first match the determinants and then descend the isomorphism cover to a totally real field. Starting with \cref{lem:globalize}, adjoin $J$ and $\mu_{p^*}$ to $L$. Denote the resulting CM field and subsequent CM enlargements by $L_1$, with real subfield $K_1$. Each satisfies $L_1=LK_1$. Abelian extensions preserve the special linear subgroup by perfectness, and our other enlargements will be chosen disjoint from the normal closure of the residual extension.

By~\eqref{eq:fam} and \cref{lem:globalize} the character $\det\bar V_o/\det\barR$ takes values in $(k_1^\times)^n$ on $G_{L_1}$. At this stage $L_1/L$ is Galois and $\mu_n(\Fp)\subset k_1$. Thus Qian's root extraction lemma~\cite[Lemma 2.1]{Qian} gives, after a disjoint totally real base change, a character $\chi:G_{L_1}\to k_1^\times$ satisfying
\[
                          \det(\chi\barR)=\det\bar V_o .
\]

After an abelian extension of $L_1$ we have $\chi\chi^{c_0}=1$. Indeed the product is invariant under conjugation and is trivial on $c_vc_0$ for every real conjugation $c_v$, since $c_0$ inverts $c_vc_0$. Thus in the extension it cuts out, all real conjugations give the same central involution, so this extension is CM. Twisting $\barR$ by $\chi$ preserves the pairing at $c_0$.

On $Y_{L_1}$ the systems $\bar V$ and $\chi\barR$ have isomorphic determinant lines because the geometric image of $\bar V$ is special linear. We identify these lines using the bases at $o$ with common matrix $C_0$. The section at $o$ supplies $c_0$ in the arithmetic fundamental group. Both systems extend to polarized systems on $Y_{K_1}$ with multiplier trivial over $L_1$ and equal to $-1$ at $c_0$. For $\bar V$ this follows from
\[
      P_{c_0}(hx,c_0hc_0 y)=P_{c_0}(x,y)\qquad
                       (h\in\pi_1(Y_{L_1},\bar o)),
\]
since $\mu_p\subset L_1$. This explains the inverse pairing matrix in \cref{lem:globalize}.

The determinant-preserving isomorphisms from $\chi\barR$ to $\bar V$ form a finite \'etale cover. For target and source matrices $A$ and $B$ its descent to $Y_{K_1}$ is given on fibres by
\begin{equation}\label{eq:descent}
    X\longmapsto
    \begin{cases}
       AXB^{-1}&\text{over }L_1,\\
       AX^{-t}B^{-1}&\text{on the other coset}.
    \end{cases}
\end{equation}
The multipliers cancel in the group law and determinant one is preserved on the subgroup and at $c_0$. The cover is geometrically connected by~\eqref{eq:fam}. At any real place a point above $o$ is a solution of $XBX^t=A$ with determinant one. The symmetric matrices $A,B$ have equal determinant by~\eqref{eq:descent}. In odd characteristic they are isometric by the classification of symmetric forms over finite fields, and a reflection adjusts the determinant. In characteristic two both are nonalternating, so they are isometric over $k_1$ and the determinant of an isometry is necessarily one.

We enlarge $K_1$ so that at $p$ the source is trivial and the completions satisfy (i) of \cref{pr:lift}. Over these completions we take the open sets of \cref{lem:near}, choosing the valuation there after the field enlargement, or the ordinary neighbourhood of $o$ in rank two. Both local systems are trivial at the chosen points, and the places split in $L_1$. The cover therefore has local points meeting all these open conditions. Moret--Bailly's theorem in the form of~\cite[Proposition 4.2]{Qian}, with the real and $p$-adic places split and the residual extension avoided, gives a point over a totally real extension. Over the corresponding CM field, still denoted by $L_1$, the image $y$ of this point satisfies $\bar V_y\simeq\chi\barR$. Thus $V_y$ is irreducible by~\eqref{eq:image}, and \cref{lem:near} applies for $n\ge3$.

To normalize the jumps and the multiplier, apply~\cite[Lemma 4.1.5]{CHT} to the character $\epsilon^{d_0+1-n}$ of the totally real field and the integers $-M_\kappa$ on one embedding from each conjugate pair. The character is crystalline at $p$ and has the same value at all real conjugations. We obtain a character $\psi$ of $G_{L_1}$ with $\psi\psi^{c_0}=\epsilon^{d_0+1-n}$. By~\eqref{eq:weights} its jumps at the other embeddings are also $-M_\kappa$. Since $\mu_p\subset L_1$, the reduction $\bar\psi$ satisfies $\bar\psi\bar\psi^{c_0}=1$. Writing brackets for Teichm\"uller lifts, set
\[
                      R^0=V_y\otimes\psi\,[\chi\bar\psi]^{-1}.
\]
This reduces to $\barR$, has jumps $0,\ldots,n-1$ and satisfies $(R^0)^{c_0}\simeq(R^0)^\vee\epsilon^{1-n}$.

A final disjoint totally real enlargement kills the finite inertial types at $p$. At every other ramified place we prescribe completions splitting the CM extension, trivializing the residual representation and the finite part of inertia, and containing the desired roots of unity. Quasi-unipotence gives these extensions. The single monodromy block persists under restriction, as do ordinary crystalline slopes in rank two after removal of the finite twists. No additional ramification arises by restriction. Writing $K'$ for the resulting real field, $L'=LK'$ contains $\mu_{p^*}$ and is quadratic over $K'$, hence equals $K'(\mu_{p^*})$.
\end{proof}

\section{Ordinary deformation rings}\label{sec:local}

Over $L'/K'$ we will impose distinct characters on the graded lines of an ordinary flag. Their restrictions to the torsion in the local units distinguish the lines in characteristic zero. Their reductions are all trivial, so the special fibre can contain every flag needed for \cref{pr:finite}.

From now until the proof of that proposition we use the notation of \cref{sec:deform} over $L'/K'$, with $\barR$ restricted to $G_{L'}$ and $D=[K':\Q]b$. We choose the places of $L'$ above $p$ over the previously chosen places of $L$. Take a Taylor--Wiles place $v_1$ of level one outside $\Sigma_p\cup\Sigma_b$ above an odd rational prime unramified in $K'$, available by~\eqref{eq:image} and Chebotarev. Put $\Sigma=\Sigma_p\cup\Sigma_b\cup\{v_1\}$.

\Needspace{3\baselineskip}
\begin{definition}\label{def:ordinary}
For $v\mid p$ identify $L'_{\wt v}=K'_v$ and write $d_v=[K'_v:\Q_p]$. In \cref{pr:lift} we take $d_v\ge2b+2$ and $|\mu_{p^\infty}(K'_v)|\ge2n$. Let $\theta_{v,1},\ldots,\theta_{v,n}$ be characters of $\OO_{K'_v}^\times$ of $p$-power order, trivial on $-1$ and pairwise distinct on $\mu_{p^\infty}(K'_v)$. We regard them as characters of inertia by reciprocity. Over $\Spec R_v^\sq$ let $\cF_v$ be the closed subscheme of the full flag variety parametrizing invariant flags with inertia on the $j$-th graded line, starting from the first subspace, given by
\begin{equation}\label{eq:inertia}
                     \xi_{v,j}=(\epsilon^{1-j}\theta_{v,j})|_{I_{K'_v}} .
\end{equation}
Let $R_v^{\rm ord}$ be the coordinate ring of the scheme-theoretic image under the proper map forgetting the flag.
\end{definition}

\begin{proposition}\label{pr:flag}
The ring $R_v^{\rm ord}$ is geometrically integral and $\OO$-flat of relative dimension $n^2+d_v b$. Its special fibre contains every point admitting, after scalar extension, a full invariant flag with unramified graded characters.
\end{proposition}

\begin{proof}
We first work with a fixed flag. Put $m=d_v+2$ and $p^s=|\mu_{p^\infty}(K'_v)|$. Since the residual representation is trivial, lifts to Artin coefficient rings factor through the maximal pro-$p$ quotient of $G_{K'_v}$. Since $p^s>2$, the Demu\v{s}kin presentation~\cite[Corollary 4.3]{Serre} has $m$ generators $x_r$ and one relation
\begin{equation}\label{eq:dem}
       x_1^{p^s}[x_1,x_2]\cdots[x_{m-1},x_m]=1,
                   \qquad [x,y]=xyx^{-1}y^{-1} .
\end{equation}
The diagonal characters contribute $n$ free unramified parameters. The strict upper entries of the generators contribute $mb$ variables with $b$ equations from~\eqref{eq:dem}.

We show that the equations modulo $\varpi$ form a regular sequence by restricting their initial forms to a linear subspace. Equip $k^m$ with the alternating form $\langle\, ,\,\rangle$ pairing the successive coordinate pairs in~\eqref{eq:dem}. Write $u_i e$ for the first-order diagonal entries, where $e$ spans the unramified line, and $X_{ij}\in k^m$ for the variables at position $(i,j)$ on the generators. The power term has degree greater than two in characteristic $p$. The quadratic terms of the commutators are
\begin{equation}\label{eq:cup}
 (u_i-u_j)\langle e,X_{ij}\rangle+
      \sum_{i<h<j}\langle X_{ih},X_{hj}\rangle \qquad (i<j).
\end{equation}
Choose $f$ with $\langle e,f\rangle=1$. By the bound on $d_v$, $(ke+kf)^\perp$ contains mutually orthogonal symplectic pairs $a_{ij},b_{ij}$ indexed by $j>i+1$. On the space with coordinates $z_{ij}$ for $i<j$ we put $u_n=0$ and $u_i-u_{i+1}=z_{i,i+1}$. Starting with $X_{i,i+1}=z_{i,i+1}f$ and all other $X_{ij}=0$, we add $z_{ij}a_{ij}$ to $X_{i,i+1}$ and $z_{ij}b_{ij}$ to $X_{i+1,j}$ for each $j>i+1$.

For $n=5$ the four summands of $X_{23}$ lie in mutually orthogonal planes. In \cref{fig:pairings} the arrows entering $X_{23}$ use $z_{13}b_{13}$ and $z_{23}f$, while those leaving it use $z_{24}a_{24}$ and $z_{25}a_{25}$.

\begin{figure}[ht]
  \centering
  \includegraphics{figures/pairings.pdf}
  \caption{The nonzero terms of~\eqref{eq:cup} after restriction for $n=5$. Solid arrows pair $z_{ij}a_{ij}$ with $z_{ij}b_{ij}$ and dashed arrows pair $(u_i-u_{i+1})e$ with $z_{i,i+1}f$.}
  \label{fig:pairings}
\end{figure}

In any rank the first term of~\eqref{eq:cup} gives $z_{i,i+1}^2$ for $j=i+1$ and vanishes otherwise. For $j>i+1$ orthogonality leaves only the summand with $h=i+1$, in which $z_{ij}a_{ij}$ pairs with $z_{ij}b_{ij}$. Thus~\eqref{eq:cup} restricts to $z_{ij}^2$ for every $i<j$. The initial forms therefore have height $b$, so they form a regular sequence. Lifting first through the maximal ideal filtration and then modulo powers of $\varpi$ gives a flat complete intersection over $\OO$.

For integrality we use the same presentation before passing to the special fibre. Give an upper entry $(i,j)$ degree $j-i$ and diagonal parameters degree zero. The equations are homogeneous for these degrees. In degree $j-i$ the equation at $(i,j)$ is linear in the entries at this position, with remaining terms in entries of lower degree. To eliminate one entry in each equation after inverting $p$, write $s_r$ for the ratio of the $i$-th and $j$-th diagonal characters on $x_r$, and divide the $(i,j)$ entry of each generator by its $j$-th diagonal entry. Modulo the lower-degree entries the multiplication rule is $(u,s)(v,t)=(u+sv,st)$. The first commutator in~\eqref{eq:dem} contributes
\[
                   (1-s_2)w_1+(s_1-1)w_2 ,
\]
where $w_r$ is the normalized entry on $x_r$. As $s_1^{p^s}=1$, the coefficient of $w_2$ in the relation is $s_1-1$. The image of $x_1$ generates the torsion in the abelianization by~\eqref{eq:dem}. The cyclotomic character kills this torsion, since its image lies in the torsion-free group $1+p^*\Z_p$ by \cref{pr:lift}(i). Thus $s_1$ is a fixed nontrivial root of unity by the choice of the $\theta_{v,j}$.

Over the diagonal base with $p$ inverted the graded polynomial algebra modulo the relations is therefore polynomial, by eliminating the entries on $x_2$ in increasing degree. Each homogeneous piece embeds in its localization at $p$ by flatness. Completion in positive degrees replaces the direct sum of these finite modules over the complete diagonal base by their product. The lowest nonzero homogeneous parts of two elements have nonzero product. This proves integrality, also after every finite coefficient extension.

At a closed point of $\cF_v$ the completed local ring, after a residue extension, has the presentation just proved with $b$ further parameters for the flag chart. Its relative dimension is
\[
                         n+mb-b+b=n^2+d_v b .
\]
Every component meets the fibre over the framed closed point by properness. This fibre is the full flag variety and is connected. Distinct components cannot meet, since the completions at closed points are domains. Hence $\cF_v$ is integral and flat. In characteristic zero the spectral projectors of a single inertia element mapping to the torsion generator recover the ordered flag, so the forgetful map is an isomorphism onto its image there. The dimension formula~\cite[Tag 02JU]{Stacks} gives the same dimension for the image. The argument applies after every finite extension of $\OO$, since flat base change preserves the scheme-theoretic image. Finally~\eqref{eq:inertia} reduces to the trivial character, so each flag in the statement gives a point of $\cF_v$.
\end{proof}

At $v\in\Sigma_b$ choose pairwise distinct $p$-power order characters $\theta_{v,j}$ of $k_v^\times$, trivial on $-1$. This is possible by \cref{pr:lift}(iii). Let $R_v^\theta$ be the reduced quotient of the ring imposing
\begin{equation}\label{eq:bad}
             \det(X-R_v^{\univ}(\sigma))=\prod_{j=1}^n(X-\theta_{v,j}(\sigma))
                    \qquad(\sigma\in I_{L'_{\wt v}}),
\end{equation}
where the characters are read via reciprocity. At $v_1$ we use the unrestricted ring, enlarging $\OO$ to split $\Delta_{v_1}$. Denote these local conditions, together with \cref{def:ordinary}, by $\cD$, and their completed tensor product over $\OO$ by $R_\cD$.

\begin{corollary}\label{cor:local}
The ring $R_\cD$ is $\OO$-flat and equidimensional of dimension $1+t_\Sigma+D$. All its irreducible components have the same reduced special fibre. This fibre contains the product of the loci in \cref{pr:flag}, the unramified loci at $\Sigma_b$ and the reduced special fibre of $R_{v_1}^\sq$.
\end{corollary}

\begin{proof}
At $\Sigma_b$ the residual representation is trivial, $q_v\equiv1\bmod p$ and the prescribed characters are distinct. Hence~\cite[Proposition 3.16(ii)]{Tho} gives irreducibility and dimension $1+n^2$ for the spectrum defined by~\eqref{eq:bad}, with generic point of characteristic zero, over every finite coefficient extension. Thus $R_v^\theta$ is flat and geometrically integral. Every unramified point in characteristic $p$ satisfies the equations. By~\eqref{eq:twlocal} the components at $v_1$ are formally smooth over $\OO$ of relative dimension $n^2$, with identical reduced special fibres. The assertions now follow from \cref{pr:flag} and the completed tensor product formulas~\cite[Lemma 3.3(2), (3), (5)]{BLGHT}.
\end{proof}

\section{Ordinary automorphic forms}\label{sec:forms}

We write $B_{Q,\cD}$ and $B_{Q,\cD}^\Sigma$ for the quotients of the rings in~\eqref{eq:frame} defined by $\cD$ over $L'/K'$. To construct a nonzero module for $B_{\varnothing,\cD}$, we first use the automorphic representation attached to $R^0$ in \cref{pr:lift}. Its smooth inertial characters are trivial. We then change the integral coefficients to impose the distinct characters of \cref{sec:local}. The ordinary projection commutes with this change modulo $\varpi$.

At a split place $v$ write $\OO_v$ for the ring of integers of $K'_v=L'_{\wt v}$ and $\varpi_v$ for a uniformizer. Let $B_+$ be the upper triangular Borel of $\GL_n$ with unipotent radical $N_+$. Write $I_m$ for the inverse image in $\GL_n(\OO_v)$ of the upper triangular subgroup modulo $\varpi_v^m$, $m\ge1$, and $I=I_1$. For characters $\theta_j$ of $\OO_v^\times$ of conductor exponent at most $m$, put
\[
             \theta(g)=\prod_{j=1}^n\theta_j(g_{jj})\quad(g\in I_m),
             \qquad t_i=\diag(\varpi_v1_i,1_{n-i}) .
\]
On vectors of character $\theta$ in a smooth representation $\pi$ the positive translations act by
\[
       U_t w=\sum_{u\in N_+(\OO_v)/tN_+(\OO_v)t^{-1}}\pi(ut)w,
       \qquad t=\prod_{i=1}^n t_i^{a_i},\quad a_i\ge0 .
\]
Indeed, the triangular decomposition of $I_m$ gives the indicated right cosets, and conjugation by $t$ preserves the diagonal entries on the intersection. This integral formula is independent of the level $m$ on common vectors, gives $U_tU_{t'}=U_{tt'}$, and commutes with diagonal units. It applies also to the kernel of $I\to(k_v^\times(p))^n$. On a finite free space of integral forms the projector onto the summand where all $U_{t_i}$ are invertible is the limit of factorial powers of their product. We call this the ordinary summand.

In characteristic zero the finite slope comparison~\cite[Proposition 4.4]{Hev} identifies the part of $\pi^{N_+(\OO_v)}$ where all $U_{t_i}$ are invertible with the Jacquet module for $B_+$, up to the modulus character. We use its smooth case, which is independent of the choice of algebraically closed coefficient field of characteristic zero. For a joint eigenvector of character $\theta$ in this part, let $\eta_1,\ldots,\eta_n$ be the corresponding characters in the normalized Jacquet module. They restrict to $\theta_j$ on units. For $t_i$ the index in the sum is $q_v^{i(n-i)}$ and the square root of the modulus is $q_v^{-i(n-i)/2}$. Thus, writing $\gamma_j=q_v^{(n-1)/2}\eta_j(\varpi_v)$, we obtain
\begin{equation}\label{eq:U}
          U_{t_i}\ \longmapsto\
          q_v^{i(n-i)/2}\prod_{j=1}^i\eta_j(\varpi_v)
             =q_v^{-i(i-1)/2}\prod_{j=1}^i\gamma_j.
\end{equation}
For irreducible $\pi$ the characters $\eta_j$ give its cuspidal support~\cite[Theorem 2.9 and \S2.12]{BZ}. Thus the characters in the semisimplified Weil representation of $\rec(\pi|\det|^{(1-n)/2})$ are the $\eta_j|\cdot|^{(1-n)/2}$ via reciprocity~\cite[\href{https://arxiv.org/pdf/2311.13514v2\#page=98}{arXiv, p.~98}]{Hev}.

\begin{definition}\label{def:ordforms}
Take algebraic weight zero, level $I_{m_v}$ and coefficient $\theta_v^{-1}$ at $v\in\Sigma_p\cup\Sigma_b$, where $\theta_v$ is formed from the $\theta_{v,j}$ of \cref{sec:local}. Here $m_v=1$ at $\Sigma_b$ and $m_v$ is sufficiently large above~$p$. We take first principal congruence level at $v_1$ and hyperspecial level elsewhere. Let $H_0$ be the ordinary summand at $\Sigma_p\cup\Sigma_b$ of the integral forms localized at the system of $\barR|_{G_{L'}}$ as in \cref{sec:reciprocity}.
\end{definition}

\begin{lemma}\label{lem:ordinary}
The module $H_0$ is nonzero and finite free over $\OO$. All its characteristic-zero systems satisfy the conditions $\cD$. The latter assertion holds also with added level at Taylor--Wiles places $Q$ outside $\Sigma$ and localization away from $\Sigma\cup Q$.
\end{lemma}

\begin{proof}
First take trivial characters. The jumps of $R^0$ in \cref{pr:lift} give $a=0$ in \cref{sec:reciprocity}, and $R^0$ is unramified above $v_1$. Thus its base change contributes by \cref{pr:forms} once we verify the level and ordinary conditions at $\Sigma_b\cup\Sigma_p$. At $\Sigma_b$ the local representation has Iwahori invariants since Weil--Deligne inertia is trivial, and the translations on them are invertible by the Bernstein presentation~\cite[\S3]{NT}, as $q_v$ is a unit.

At $v\mid p$ we calculate in the normalized Jacquet module. If $n\ge3$, the local representation is an unramified twist of Steinberg. The descending order of the singleton segments in~\cite[Theorem A.1 and Lemma A.4]{Hev} gives a constituent with
\[
                       \gamma_j=\alpha q_v^{j-1}.
\]
Weak admissibility for the determinant, with jumps $0,\ldots,n-1$, gives $v_p(\alpha)=0$. For $n=2$ the ordinary crystalline representation has slopes $0,1$ in units of $v_p(q_v)$. Both orders occur in the Jacquet module of the generic spherical principal series~\cite[\S2.12]{BZ}, so we take the unit root first. In both cases~\eqref{eq:U} gives units. The finite slope isomorphism lifts these systems to $N_+(\OO_v)$-invariants fixed by diagonal units. Smoothness then gives $I_{m_v}$-fixed vectors for $m_v$ sufficiently large. This proves nonvanishing with trivial characters.

All the $\theta_{v,j}$ reduce to one. Evaluation on double cosets as in \cref{def:forms} identifies the two reductions with their spherical Hecke operators and positive translations. Localization and ordinary projection preserve this identification, proving the first assertion.

For a system with the prescribed characters, the calculation of the cuspidal support gives~\eqref{eq:bad} at $\Sigma_b$. At $v\mid p$ a joint eigenvector on the ordinary summand is in the slope zero part of the $N_+(\OO_v)$-invariants of~\cite[Definitions 4.6 and 4.26]{Hev}. Indeed the $t_i$, the inverse of the central $t_n$ and the diagonal units generate the positive diagonal monoid, and our weight is zero. By \cref{pr:forms} the base change is regular algebraic, conjugate self-dual and cuspidal. Hevesi's ordinary local--global compatibility theorem~\cite[Theorem 4.27]{Hev}, applied with the upper Borel, gives a Galois flag whose $j$-th line has jump $j-1$ at every embedding. Its Weil character is the $j$-th ordinary character twisted by $|\cdot|^{1-j}$, so its smooth inertia is $\theta_{v,j}$. The Galois character on inertia is therefore~\eqref{eq:inertia}. Intersecting with a stable lattice gives a saturated flag. These arguments apply unchanged with the additional level at $Q$.
\end{proof}

For a set $Q$ of Taylor--Wiles places write $\Delta_Q=\prod_{v\in Q}\Delta_v$ and order the eigenvalues $\bar\alpha_{v,1},\ldots,\bar\alpha_{v,n}$ of $\barR(\Frob_{\wt v})$. We change the level in \cref{def:ordforms} at $v\in Q$ to the kernel of $I\to\Delta_v$, omitting $Q$ from the localization. Let $H_Q$ denote the simultaneous generalized summand on which, in the residue field of the operator algebra,
\begin{equation}\label{eq:order}
            U_{t_i}\equiv\prod_{j=1}^i\bar\alpha_{v,j}
                         \qquad(v\in Q,\ 1\le i\le n).
\end{equation}
The coefficient ring $\OO$ is fixed as $Q$ varies.

\begin{lemma}\label{lem:levels}
The module $H_Q$ is free over $\OO[\Delta_Q]$ and $(H_Q)_{\Delta_Q}\simeq H_0$. It is a $B_{Q,\cD}$-module, with the action of $\OO[\Delta_Q]$ given by the ordered inertia characters of~\eqref{eq:twlocal}.
\end{lemma}

\begin{proof}
By the triviality of the stabilizers at $v_1$, the double cosets above each Iwahori double coset form a free $\Delta_Q$-orbit. Thus the integral forms before projection are free over $\OO[\Delta_Q]$. The projections are commuting idempotents and this group ring is local, so their image is free. The norm identifies its coinvariants with its invariants, which are the summand~\eqref{eq:order} at Iwahori level.

To compare this summand with hyperspecial level it suffices to work modulo $\varpi$ at one place $v\in Q$ at a time. Let $M_v$ be the smooth space of forms over $k$ obtained by varying the level at $v$ and fixing the other levels. Put $K_v^0=\GL_n(\OO_v)$. In the Bernstein presentation of~\cite[\S3]{NT} set $X_j=q_v^{(n-1)/2}x_j$, adjoining a square root of $q_v$ if necessary. Then $\prod_{j\le i} X_j=q_v^{i(i-1)/2}U_{t_i}$, and the elementary symmetric functions act at spherical level by~\eqref{eq:satake}. Put $S=k[X_1^{\pm1},\ldots,X_n^{\pm1}]$. Since $q_v\equiv1\bmod p$, Newton and Thorne~\cite[Proposition 3.1]{NT} show that the map
\[
          M_v^{K_v^0}\otimes_{S^{S_n}} S\longrightarrow M_v^I,
                        \qquad u\otimes s\longmapsto su
\]
is an isomorphism after inverting $\prod_{i<j}(X_i-X_j)$. At the ordered tuple of~\eqref{eq:order} this product is a unit. The completed local rings of $S^{S_n}$ at the unordered tuple and of $S$ at the ordered tuple are isomorphic by Hensel's lemma for simple roots. Thus inclusion followed by projection induces the desired isomorphism modulo $\varpi$. It commutes with the operators at all other places. Iterating and using freeness over $\OO$ gives the integral isomorphism.

By \cref{cor:hecke,lem:ordinary} we have an action of $B_{Q,\cD}$. The ordered inertia characters are independent of the framing. Over $\Qp$, on each $\Delta_v$-eigenspace the Jacquet module calculation identifies the characters on diagonal units with the inertial characters of the corresponding Galois representation. Equations~\eqref{eq:U} and~\eqref{eq:order} put them in the order of~\eqref{eq:twlocal} since the residual Frobenius roots are distinct. The two actions of $\OO[\Delta_Q]$ therefore agree by torsion freeness.
\end{proof}

\section{Finiteness of the global deformation rings}\label{sec:patch}

Over the auxiliary field $L'=K'(\mu_{p^*})$ the character $\delta\bar\epsilon$ is trivial. In particular $h^0(G,M^*)=1$ in~\eqref{eq:g}. We will leave one dimension in $U_Q$ for classes coming from the cyclotomic extension.

\begin{lemma}\label{lem:tw}
There is an integer $r$ such that for every $a\ge1$ we can choose $r$ Taylor--Wiles places of level $a$ with
\[
                        \dim U_Q\le1,\qquad g_Q\le nr-D.
\]
\end{lemma}

\begin{proof}
By Guralnick, Herzig and Tiep~\cite[Theorem 11.5(ii)]{GHT} the natural representation of $\SL_n(k_1)$ is adequate for $k_1$ sufficiently large. Indeed the algebraic group $\SL_n$ is connected and the representation is faithful and absolutely irreducible. After scalar extension to $k$, vanishing of $H^1$ for the scalar line and for the quotient of $M$ by this line gives $H^1(\SL_n(k_1),M)=0$, also when $p\mid n$. The same holds for any intermediate group in $\GL_n(k_1)$ by inflation--restriction, since its quotient by $\SL_n(k_1)$ has order prime to $p$.

Consider a class in $U_\varnothing$ nonzero on $G_{L'(\mu_{p^\infty})}$. On this subgroup $M^*=M$, so by~\eqref{eq:image} and the vanishing just proved a representing cocycle has a nonzero value $Y$ on some element of the kernel of $\barR$ there. By the rank-one projector argument in \cref{lem:transverse}, some split regular semisimple element of $\SL_n(k_1)$ has an eigenbasis in which $Y$ has a nonzero diagonal entry. Multiplying a lift of that element on the left by the kernel element adds $Y$ to its cocycle value. For one lift the value is therefore nonzero in the coinvariants. Chebotarev applied to the cocycle, $\barr$ and the $p^a$-th roots of unity gives a Taylor--Wiles place at which the class is nonzero.

Classes vanishing on this subgroup are inflated from $\Gal(L'(\mu_{p^\infty})/K')\simeq C_2\times\Z_p$ with values in the invariant line of scalars. Complex conjugation generates $C_2$. At $2$ the map on real $H^1$ from the scalar line is injective, since the identity matrix corresponds to the nonalternating $C_c$ and the norm image consists of alternating matrices. Hence the real local conditions leave at most the dimension contributed by $\Z_p$.

The zero local conditions at $Q$ force a class of $U_Q$ to descend to $G_{K',\Sigma}$, as the cocycle vanishes on the added inertia groups. Applying the preceding argument successively to the subspace of $U_\varnothing$ vanishing at the chosen places gives the first bound. Chebotarev supplies any additional places needed to take a fixed $r$ with $nr\ge D$. The second bound follows from~\eqref{eq:g}.
\end{proof}

\Needspace{3\baselineskip}
\begin{proposition}\label{pr:finiteaux}
Over $L'/K'$ the ring $B_{\varnothing,\cD}$ is finite over $\OO$.
\end{proposition}

\begin{proof}
For each $a$ choose $Q$ as in \cref{lem:tw}. By \cref{pr:presentation} there are surjections
\begin{equation}\label{eq:surj}
       R_\infty=R_\cD[[z_1,\ldots,z_{nr-D}]]
             \longrightarrow B_{Q,\cD}^\Sigma
             \longrightarrow B_{\varnothing,\cD},
\end{equation}
where the second sets the added inertia and the frame parameters to their trivial values. Write $\mathbf f=(f_1,\ldots,f_{t_\Sigma})$ for the parameters in~\eqref{eq:frame} and set
\[
       S_\infty=\OO[[\Z_p^{nr}]][[\mathbf f]],\qquad
       S_a=\OO[\Delta_Q][[\mathbf f]] .
\]
Choosing generators of the cyclic factors gives $S_\infty\twoheadrightarrow S_a$. The kernels tend to zero in the maximal ideal topology since the orders are divisible by $p^a$. Write $\mI=\ker(S_\infty\to\OO)$ for the augmentation ideal, including the frame parameters. Ordered inertia and the frames make $B_{Q,\cD}^\Sigma$ an $S_a$-algebra, and its quotient by $\mI$ is $B_{\varnothing,\cD}$. By \cref{lem:ordinary,lem:levels} the module $H_Q[[\mathbf f]]$ is free over $S_a$ of rank $h=\rk_\OO H_0>0$ with a compatible action of $B_{Q,\cD}^\Sigma$.

We use the algebraic patching argument of~\cite[\href{https://arxiv.org/pdf/0912.1054v2\#page=19}{arXiv, pp.~19--21, proof of the sublemma}]{BLGG} for the composite surjection in~\eqref{eq:surj} and the free module with its $R_\infty$-action. Modulo fixed powers of the maximal ideals of $B_{\varnothing,\cD}$ and $S_\infty$ there are only finitely many such pairs up to isomorphism, and the modules have rank $h$ for all large $a$. Patching gives a surjection $\phi:R_\infty\twoheadrightarrow B_{\varnothing,\cD}$ and an $R_\infty$-module $H_\infty$ free of rank $h$ over $S_\infty$.

We need the scalar action of $S_\infty$ to factor through $R_\infty$ compatibly with $\phi$. For each parameter $y$ of $S_\infty$ in $\mI$, the pair $(y\,\mathrm{id},0)$ belongs to the image of
\[
        R_\infty\longrightarrow\End_{S_\infty}(H_\infty)
                                    \times B_{\varnothing,\cD}.
\]
Indeed it belongs to the image modulo every pair of powers just considered, by lifting $y$ through the first surjection of~\eqref{eq:surj}. The image is closed by compactness. Choosing these preimages gives $S_\infty\to R_\infty$ with $\phi(\mI R_\infty)=0$.

By \cref{cor:local},
\[
                 \dim R_\infty=1+t_\Sigma+nr=\dim S_\infty .
\]
The image of $R_\infty$ in $\End_{S_\infty}(H_\infty)$ is finite over $S_\infty$ and contains it faithfully. The support of $H_\infty$ thus contains an irreducible component of $\Spec R_\infty$. By \cref{cor:local} all components have the same reduced special fibre, so the support contains $V(\varpi)$. Its intersection with $V(\varpi,\mI)$ has dimension zero by finiteness over $S_\infty$. Hence $R_\infty/(\varpi,\mI)$ and its quotient $B_{\varnothing,\cD}/\varpi$ are Artinian. Completeness proves the proposition.
\end{proof}

\begin{proof}[Proof of \cref{pr:finite}]
Take the fields and residual representation from \cref{pr:lift}. For the original deformation problem over $L/K$ put
\[
                  T=(B(\mathbf P,\omega)/\varpi)_{\red}.
\]
We may assume $T\ne0$. We claim that the universal representation over $T$, restricted to $G_{L'}$, satisfies $\cD$. At a chosen place over $p$ its local map factors through $A_x$ by \cref{lem:points}(i). The flag in part (ii) has constant inertia on its graded lines, which therefore become unramified over $L'$ since the local residual representation becomes trivial. Thus \cref{pr:flag} applies. At $v_0$ the characters of $\omega$ reduce to one, so the representation is unramified there by~\eqref{eq:twlocal}. It follows that the restrictions at $\Sigma_b$ satisfy~\eqref{eq:bad}. In both applications a map from a local ring factors through the required quotient if it does so at every minimal prime of $T$, by reducedness. The polarization restricts with the required multiplier since $L'=LK'$.

By \cref{pr:finiteaux} every map $B_{\varnothing,\cD}\to T$ factors through the residue field. Thus the restriction is conjugate to a constant representation and has finite image. Since $G_{L'}$ has finite index in $G_L$, the original image is finite as well. Its characteristic polynomial coefficients are constant in $T$. Indeed, over every minimal prime the eigenvalues are roots of unity of bounded order. Some common power of the residue field Frobenius fixes all the coefficients and hence fixes them in $T$. In a local ring of characteristic $p$ any element fixed by this power equals its residue, since their difference lies in the maximal ideal and is fixed by the same power. The coefficients topologically generate $T$ by \cref{sec:deform}, whence $T=k$. The special fibre is Artinian, which proves finiteness over $\OO$ and completes the proof of \cref{th:count,th:main}.
\end{proof}

\subsection*{AI Declaration}
The proof was discovered and the manuscript drafted with OpenAI's Codex under the direction of the author. The author takes full responsibility for the content.


\begingroup
\small
\begin{thebibliography}{BLGHT11}
\raggedright

\bibitem[AHTW26]{AHTW}
L.~A'Campo, B.~Hevesi, J.~A.~Thorne and D.~Whitmore,
\emph{Adjoint Bloch--Kato Selmer groups of regular algebraic automorphic Galois representations},
\href{https://arxiv.org/abs/2607.11769v1}{arXiv:2607.11769v1}.

\bibitem[All16]{Allen}
P.~B.~Allen, \emph{Deformations of polarized automorphic Galois representations and adjoint Selmer groups},
Duke Math. J. \textbf{165} (2016), 2407--2460,
\href{https://arxiv.org/abs/1411.7661v2}{arXiv:1411.7661v2}.

\bibitem[ACC+23]{ACC}
P.~B.~Allen, F.~Calegari, A.~Caraiani, T.~Gee, D.~Helm, B.~V.~Le Hung, J.~Newton, P.~Scholze, R.~Taylor and J.~A.~Thorne,
\emph{Potential automorphy over CM fields},
Ann. of Math. (2) \textbf{197} (2023), 897--1113,
\href{https://arxiv.org/abs/1812.09999v2}{arXiv:1812.09999v2}.

\bibitem[BLGG11]{BLGG}
T.~Barnet-Lamb, T.~Gee and D.~Geraghty,
\emph{The Sato--Tate conjecture for Hilbert modular forms},
J. Amer. Math. Soc. \textbf{24} (2011), 411--469,
\href{https://arxiv.org/abs/0912.1054v2}{arXiv:0912.1054v2}.

\bibitem[BLGHT11]{BLGHT}
T.~Barnet-Lamb, D.~Geraghty, M.~Harris and R.~Taylor,
\href{https://doi.org/10.2977/PRIMS/31}{\emph{A family of Calabi--Yau varieties and potential automorphy II}},
Publ. Res. Inst. Math. Sci. \textbf{47} (2011), 29--98.

\bibitem[BLL26]{BLL}
R.~Bartlett, B.~V.~Le Hung and B.~Levin, with an appendix by A.~Dotto,
\emph{Resolutions of spaces of crystalline representations and modularity},
\href{https://arxiv.org/abs/2604.17466v2}{arXiv:2604.17466v2}.

\bibitem[BZ77]{BZ}
I.~N.~Bernstein and A.~V.~Zelevinsky,
\href{https://www.numdam.org/item/ASENS_1977_4_10_4_441_0/}{\emph{Induced representations of reductive $p$-adic groups. I}},
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{10} (1977), 441--472.

\bibitem[BM02]{BM}
C.~Breuil and A.~M\'ezard,
\href{https://doi.org/10.1215/S0012-7094-02-11522-1}{\emph{Multiplicit\'es modulaires et repr\'esentations de $\GL_2(\Z_p)$ et de $\Gal(\overline{\Q}_p/\Q_p)$ en $\ell=p$}}, with an appendix by G.~Henniart,
Duke Math. J. \textbf{115} (2002), 205--310.

\bibitem[Cal12]{Cal}
F.~Calegari, \emph{Even Galois representations and the Fontaine--Mazur conjecture. II},
J. Amer. Math. Soc. \textbf{25} (2012), 533--554,
\href{https://arxiv.org/abs/1012.4819v2}{arXiv:1012.4819v2}.

\bibitem[CEG+16]{CEG}
A.~Caraiani, M.~Emerton, T.~Gee, D.~Geraghty, V.~Pa\v{s}k\=unas and S.~W.~Shin,
\emph{Patching and the $p$-adic local Langlands correspondence},
Camb. J. Math. \textbf{4} (2016), 197--287,
\href{https://arxiv.org/abs/1310.0831v5}{arXiv:1310.0831v5}.

\bibitem[CZ25]{CZ}
R.~Chen and J.~Zou,
\emph{Arthur's multiplicity formula for even orthogonal and unitary groups},
J. Eur. Math. Soc. \textbf{27} (2025), 4769--4843,
\href{https://arxiv.org/abs/2103.07956v3}{arXiv:2103.07956v3}.

\bibitem[Che14]{Che}
G.~Chenevier, \emph{The $p$-adic analytic space of pseudocharacters of a profinite group and pseudorepresentations over arbitrary rings},
in \emph{Automorphic Forms and Galois Representations}, Vol.~1, Cambridge University Press, 2014, 221--285,
\href{https://arxiv.org/abs/0809.0415v2}{arXiv:0809.0415v2}.

\bibitem[CHT08]{CHT}
L.~Clozel, M.~Harris and R.~Taylor,
\href{https://doi.org/10.1007/s10240-008-0016-1}{\emph{Automorphy for some $\ell$-adic lifts of automorphic mod $\ell$ Galois representations}},
Publ. Math. IH\'ES \textbf{108} (2008), 1--181.

\bibitem[GLN]{GLN}
\texttt{constantterm/gln}, \emph{Langlands reciprocity for $\GL_n$ over number fields},
\href{https://github.com/constantterm/gln/tree/9924a353b78b2920c20fdf585ae0e302d6206451}{Lean source, revision \texttt{9924a353b78b}}.

\bibitem[EG14]{EG14}
M.~Emerton and T.~Gee,
\emph{A geometric perspective on the Breuil--M\'ezard conjecture},
J. Inst. Math. Jussieu \textbf{13} (2014), 183--223,
\href{https://arxiv.org/abs/1109.4226v3}{arXiv:1109.4226v3}.

\bibitem[EG23]{EG}
M.~Emerton and T.~Gee,
\emph{Moduli stacks of \'etale $(\varphi,\Gamma)$-modules and the existence of crystalline lifts},
Annals of Mathematics Studies \textbf{215}, Princeton University Press, 2023,
\href{https://arxiv.org/abs/1908.07185v4}{arXiv:1908.07185v4}.

\bibitem[EGerr]{EGerr}
M.~Emerton and T.~Gee,
\emph{Moduli stacks of $(\varphi,\Gamma)$-modules: errata}, corrections to~\cite{EG}.

\bibitem[EGPZ26]{EGPZ}
M.~Emerton, T.~Gee, L.~Pan and X.~Zhu,
\emph{Prescribed lifts of $2$-dimensional representations},
\href{https://arxiv.org/abs/2606.25485v2}{arXiv:2606.25485v2}.

\bibitem[FLH25]{FLH}
T.~Feng and B.~Le Hung,
\emph{Mirror symmetry and the Breuil--M\'ezard conjecture},
\href{https://arxiv.org/abs/2310.07006v4}{arXiv:2310.07006v4}.

\bibitem[GHS18]{GHS}
T.~Gee, F.~Herzig and D.~Savitt,
\emph{General Serre weight conjectures},
J. Eur. Math. Soc. \textbf{20} (2018), 2859--2949,
\href{https://arxiv.org/abs/1509.02527v3}{arXiv:1509.02527v3}.

\bibitem[GK14]{GK}
T.~Gee and M.~Kisin,
\emph{The Breuil--M\'ezard conjecture for potentially Barsotti--Tate representations},
Forum Math. Pi \textbf{2} (2014), e1,
\href{https://arxiv.org/abs/1208.3179v5}{arXiv:1208.3179v5}.

\bibitem[Gue11]{Gue}
L.~Guerberoff, \emph{Modularity lifting theorems for Galois representations of unitary type},
Compos. Math. \textbf{147} (2011), 1022--1058,
\href{https://arxiv.org/abs/0906.4189v3}{arXiv:0906.4189v3}.

\bibitem[GHT17]{GHT}
R.~Guralnick, F.~Herzig and P.~H.~Tiep,
\emph{Adequate subgroups and indecomposable modules},
J. Eur. Math. Soc. \textbf{19} (2017), 1231--1291,
\href{https://arxiv.org/abs/1405.0043v3}{arXiv:1405.0043v3}.

\bibitem[HT01]{HT}
M.~Harris and R.~Taylor, \href{https://doi.org/10.1515/9781400837205}{\emph{The geometry and cohomology of some simple Shimura varieties}},
Annals of Mathematics Studies \textbf{151}, Princeton University Press, 2001.

\bibitem[Hev24]{Hev}
B.~Hevesi, \emph{Ordinary parts and local--global compatibility at $\ell=p$},
\href{https://arxiv.org/abs/2311.13514v2}{arXiv:2311.13514v2}.

\bibitem[Kat09]{Katz}
N.~M.~Katz, \href{https://doi.org/10.1007/978-0-8176-4747-6_4}{\emph{Another look at the Dwork family}},
in \emph{Algebra, Arithmetic, and Geometry}, Birkh\"auser, 2009, 89--126.

\bibitem[Kis08]{Kis}
M.~Kisin, \href{https://doi.org/10.1090/s0894-0347-07-00576-0}{\emph{Potentially semi-stable deformation rings}},
J. Amer. Math. Soc. \textbf{21} (2008), 513--546.

\bibitem[Kis10]{KisICM}
M.~Kisin, \href{https://www.mathunion.org/fileadmin/ICM/Proceedings/ICM2010.2/ICM2010.2.pdf\#page=302}{\emph{The structure of potentially semi-stable deformation rings}},
Proceedings of the International Congress of Mathematicians, Hyderabad, 2010, Vol.~II, 294--311.

\bibitem[Mil06]{Milne}
J.~S.~Milne, \emph{Arithmetic duality theorems}, second edition,
BookSurge, 2006.

\bibitem[MW89]{MW}
C.~M\oe glin and J.-L.~Waldspurger, \href{https://www.numdam.org/item/ASENS_1989_4_22_4_605_0/}{\emph{Le spectre r\'esiduel de $\GL(n)$}},
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{22} (1989), 605--674.

\bibitem[NT23]{NT}
J.~Newton and J.~A.~Thorne,
\emph{Adjoint Selmer groups of automorphic Galois representations of unitary type},
J. Eur. Math. Soc. \textbf{25} (2023), 1919--1967,
\href{https://arxiv.org/abs/1912.11265v3}{arXiv:1912.11265v3}.

\bibitem[Pa\v s15]{Pas}
V.~Pa\v{s}k\=unas, \emph{On the Breuil--M\'ezard conjecture},
Duke Math. J. \textbf{164} (2015), 297--359,
\href{https://arxiv.org/abs/1209.5205v3}{arXiv:1209.5205v3}.

\bibitem[Qia23]{Qian}
L.~Qian, \emph{Potential automorphy for $\GL_n$},
Invent. Math. \textbf{231} (2023), 1239--1275,
\href{https://arxiv.org/abs/2104.09761v1}{arXiv:2104.09761v1}.

\bibitem[Ser64]{Serre}
J.-P.~Serre, \href{https://www.numdam.org/item/SB_1962-1964__8__145_0/}{\emph{Structure de certains pro-$p$-groupes}},
S\'eminaire Bourbaki, Vol.~8 (1962--1964), exp.~252, 145--155.

\bibitem[Stacks]{Stacks}
The Stacks Project Authors, \emph{The Stacks Project}, Tags
\href{https://stacks.math.columbia.edu/tag/00R4}{00R4} and
\href{https://stacks.math.columbia.edu/tag/02JU}{02JU}.

\bibitem[Tay06]{Taylor}
R.~Taylor, \href{https://doi.org/10.4171/dms/4/22}{\emph{On the meromorphic continuation of degree two $L$-functions}},
Doc. Math., Extra Volume: John H.~Coates' Sixtieth Birthday (2006), 729--779.

\bibitem[Tho12]{Tho}
J.~Thorne, \emph{On the automorphy of $\ell$-adic Galois representations with small residual image},
J. Inst. Math. Jussieu \textbf{11} (2012), 855--920,
\href{https://arxiv.org/abs/1107.5989v1}{arXiv:1107.5989v1}.

\bibitem[Tun21]{Tung}
S.-N.~Tung, \emph{On the modularity of $2$-adic potentially semi-stable deformation rings},
Math. Z. \textbf{298} (2021), 107--159,
\href{https://arxiv.org/abs/1908.06174v3}{arXiv:1908.06174v3}.

\end{thebibliography}
\endgroup
\end{document}